\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathptmx,tgtermes,microtype,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Pressure and multifractal spectra for expanding maps with a common input},pdfauthor={Mark Gladden - Astra 6.3}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\dim_{\rm H}}
\newcommand{\PK}{\dim_{\rm P}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cM}{\mathcal M}

\newcommand{\cF}{\mathcal F}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\definecolor{navy}{HTML}{153F61}
\definecolor{sea}{HTML}{087D73}
\definecolor{ochre}{HTML}{A64A19}
\allowdisplaybreaks[1]
\title{Pressure and multifractal spectra for expanding maps\\with a common input}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study simultaneous multiplication by integer bases from a prescribed curve or parameter patch in a torus. For pairwise multiplicatively independent bases and $C^1$ coordinate maps with nonvanishing gradients, the log moment generating function per iterate agrees near zero with normalized product dynamical pressure for sufficiently smooth observables. This gives a local real-analytic answer to Fan's pressure question for doubling and tripling. Near the Haar mean, relative to the cohomological constraints, the Hausdorff and packing spectra in parameter space equal the corresponding ambient spectra shifted by the parameter dimension minus the ambient dimension. For a mixed doubling--tripling character the first difference between the spectra has degree eight. We construct measures on the prescribed patch by combining conditional transfer operators with a uniform count of frequencies of small signed digit cost. We also treat marginal constraints within power classes. On the diagonal, suppose each of the distinct slower bases is multiplicatively independent of the fastest. A separate digit construction realizes any nonempty compact connected family of invariant laws with joint Haar projection on the slower coordinates and gives both dimensions in terms of conditional entropy.
\end{abstract}

\section{The common-input problem}\label{sec:start}

What happens to the Hausdorff and packing spectra when all coordinates start from a common input? For the expanding maps and $r$-parameter patches in Theorem~\ref{th:dim}, both spectra near the Haar mean equal their ambient values shifted by $r-d$. Even the diagonal attains both values. We realize the Hausdorff optimum with a single invariant law and the packing optimum by switching between laws that meet the same constraints.

Write $e(t)=\exp(2\pi i t)$ and $\T=\R/\Z$. In his discussion of doubling and tripling, Fan \cite[\S6.7, (6.1)]{Fan} asks for the existence and differentiability of the pressure associated with
\[
 \frac1n\sum_{j=1}^n e\big((a2^j+b3^j)x\big),\qquad a,b\in\Z.
\]
One can replace $x$ in the two terms by independent uniform starting points. This gives an ordinary expanding system on $\T^2$ with an analytic pressure near zero. Why should imposing equality of the two starting points leave that pressure unchanged? Indeed, for $ab\ne0$ a sufficiently large positive cosine tilt \emph{does} distinguish the two exponential scales.

The difficulty in passing from pressure to dimension is visible already on the diagonal. An interval of length $3^{-n}$ specifies about $n$ ternary digits and $n\log_2 3$ binary digits. Choosing its next ternary digits therefore constrains binary observations taking place much later. This unequal advance makes a change of measure designed for a fixed time horizon insufficient for computing both dimensions.

\subsection{Statements}
Fix integers $2\le b_1<\cdots<b_d$ with $\log b_i/\log b_j$ irrational for $i\ne j$. Write $T_i u=b_i u\bmod 1$, $T=\prod_i T_i$, $T_{\le i}=\prod_{j\le i}T_j$ and $S_nF=\sum_{j=0}^{n-1}F\circ T^j$, also on any indicated subsystem. Use Haar probability $du$ and natural logarithms. Let $Q$ be a closed cube of positive side in $\R^r$, $r\ge1$, and let $\phi=(\phi_1,\ldots,\phi_d)$ be $C^1$ on a neighborhood of $Q$, with values in $\T^d$. Assume
\begin{equation}\label{grad}
 0<a_0\le |\nabla\phi_i(x)|\le a_1<\infty\qquad (x\in Q,\ 1\le i\le d)
\end{equation}
in local lifts. The gradients may all be parallel. Write $dx$ for normalized volume on $Q$. For an invariant probability $\mu\in\cM(T)$ let $h_i(\mu)$ be its metric entropy on the first $i$ coordinates, with $h_0=0$. Put
\[
 \ell=\log b_d,\qquad w_i=\ell/\log b_i,\qquad
 w_{d+1}=0,\qquad c_i=w_i-w_{i+1},\qquad B_i=\sum_{j\le i}\log b_j .
\]
In particular $B_0=0$, $w_d=c_d=1$ and $\sum_i c_i B_i=d\ell$. Ordinary normalized pressure is
\begin{equation}\label{ordinary}
 P_T(F)=\lim_n\frac1n\log\int_{\T^d}\exp(S_nF)\,du
 =\max_{\mu\in\cM(T)}\left(\int F\,d\mu+h_d(\mu)-B_d\right).
\end{equation}
We use the same notation with a subscript for a subsystem.

\begin{theorem}[Local real pressure]\label{th:press}
There is a finite integer $k$ depending only on the bases such that for real $F$ in a sufficiently small $C^k(\T^d)$ ball about zero,
\begin{equation}\label{mainpress}
 \lim_n\frac1n\log\int_Q \exp\!\big(S_nF(\phi(x))\big)\,dx=P_T(F).
\end{equation}
The limit is real analytic in $F$ there. The error before division by $n$ is $o(n)$ uniformly in this ball, in translations of $\phi$, and for a fixed cube and common bounds \eqref{grad} and modulus of continuity of the gradients. In particular every fixed finite trigonometric support admits a neighborhood of zero in its coefficient space.
\end{theorem}

For a fixed $C^k$ vector $G$ define
\[
 E_z=\{x\in Q:S_nG(\phi(x))/n\longrightarrow z\},\qquad
 K_z=\{\mu\in\cM(T):\textstyle\int G\,d\mu=z\}.
\]
We work near $\int G\,du$ relative to the affine space obtained by imposing
$\lambda\cdot z=C$ whenever $\lambda\cdot G=C+g-g\circ T$ for a continuous $g$. Outside this affine space $E_z$ is empty.

\begin{theorem}[Two spectra on a prescribed patch]\label{th:dim}
For every such $G$ and all $z$ in a sufficiently small relative neighborhood, $K_z$ is nonempty and in each nonempty relatively open part of $Q$,
\begin{align}
 \HH E_z &=r-d+\frac1\ell\max_{\mu\in K_z}\sum_{i=1}^d c_i h_i(\mu),\label{hd}\\
 \PK E_z &=r-d+\frac1\ell\sum_{i=1}^d c_i\max_{\mu\in K_z}h_i(\mu).\label{pd}
\end{align}
The dimensions are in the parameter. On an immersed patch the corresponding image dimensions agree.
\end{theorem}

The full digit set in Reeve's sponge formulas \cite[Definition 1.1, Theorems 4 and 5]{Reeve}, with the coordinate order reversed, gives exactly the two terms after $r-d$ as the \emph{ambient} dimensions. Theorem~\ref{th:dim} attains both shifted values on \emph{every} prescribed patch satisfying \eqref{grad}. To see the distinction between them, put $D_i(\mu)=B_i-h_i(\mu)$. Since $\sum_i c_i B_i=d\ell$, the losses from parameter dimension are
\[
 r-\HH E_z=\frac1\ell\min_{K_z}\sum_i c_iD_i,\qquad
 r-\PK E_z=\frac1\ell\sum_i c_i\min_{K_z}D_i .
\]
All $c_i$ are positive, so the dimensions agree exactly when a single law minimizes every deficit on $K_z$. Section~\ref{sec:opt} constructs the optimizers near the Haar mean and gives invertible pressure formulas. The next example detects a failure of simultaneous minimization.

\begin{corollary}[Mixed character]\label{th:gap}
Take $d=2$, $p=b_1$, $q=b_2$, $\alpha=\log p/\log q$ and $ab\ne0$ with $a,b\in\Z$. Let $G$ be the real and imaginary parts of $e(au+bv)$. Then, for $z\in\R^2$ near zero,
\begin{equation}\label{gap}
 \PK E_z-\HH E_z
 =\frac{1-\alpha}{(q!)^2\log q}|z|^{2(q+1)}+O(|z|^{2q+3}).
\end{equation}
For $(p,q)=(2,3)$ the leading term is $(1-\log_3 2)|z|^8/(36\log 3)$. On the diagonal $(x,x)$, Theorem~\ref{th:press} applied to $F=t\cdot G$ gives Fan's limit for all sufficiently small real $t\in\R^2$.
\end{corollary}
Changing the initial time by one changes the exponent by a bounded amount. With one coefficient zero the pressure question reduces to one base. Any fixed $C^1$ graph $(\varphi(x),x)$ with $|\varphi'|$ bounded above and away from zero is covered, including either orientation. Neither convergence of the finite tilted measures in Fan's question nor a global pressure limit is asserted.

\subsection{Method and related work}
The weighted symbolic pressure, Gibbs formulas and entropy principles of Barral and Feng \cite[Theorems 1.1--1.3, 1.7--1.8 and \S4]{BF} describe the underlying product problem. In two coordinates the weights are $(1,\alpha^{-1}-1)$ for the full shift and its slow factor. The digit shifts are full, the factor is one-block and orbit sums of H\"older potentials have bounded cylinder distortion. We give a deterministic version of the conditional log integral adapted to a fixed slow input. It provides control of complex Fourier tests in addition to the usual real pressure identities.

The main geometric input is Shmerkin's theorem on dynamically driven convolutions \cite[Theorem 1.11]{Sh}. We apply it to weighted blocks of signed digits. Corso and Shmerkin \cite[Theorem 1.15, Remark 1.16 and \S6.2]{CS} give the closely related higher-rank slice estimates for products with independent contraction scales. Our application verifies separation directly on a possibly disconnected group of phases. It covers several coordinates sharing a power class as well. For two multiplicatively independent bases the real upper estimate for separate factors admits a reduction to Algom's varying-alphabet slicing theorem \cite[Theorem 1.7(1)]{AS}, detailed in Section~\ref{sec:alternative}. The lower estimate on a given graph requires control of loss of mass. We prove it by interpolation from a complex bound, without taking a complex logarithm of the restricted integral.

The local comparison is at \emph{fixed} real tilt. Related estimates for prescribed Fourier coefficients in Pouly \cite[Theorem 4.1]{Pou} use bounded aggregate weight and vanishing maximum weight in (4.5), while (4.4) permits an exponential error for fixed weights. Section~\ref{sec:char} derives a local simultaneous deviation estimate of the kind proposed in \cite[\S2.4.2]{AGKPR} and computes \eqref{gap}. Section~\ref{sec:network} treats repeated power classes and the integer obstruction. Section~\ref{sec:slow} gives a different construction, on the diagonal, for arbitrary invariant targets whose joint slow projection is Haar. It allows singular laws and does not require small tilts.

\section{A count for signed frequencies}\label{sec:count}

On the full diagonal there is a simple comparison at any \emph{fixed} order. For a real trigonometric polynomial $F$ and an integer $k\ge1$, the moments through order $k$ of $\sum_{j=J}^{J+n-1} F\circ T^j$ agree under diagonal and product Haar measure for all $n$, once $J$ is large enough depending on the support, order and bases of Section~\ref{sec:start}.

Indeed diagonal integration selects zero sums of at most $kd$ terms $a b_i^j$, with $a$ from a fixed finite list of nonzero integers. Split each sum into minimal zero subsums. Moving one term to the right and dividing by its negative gives a nondegenerate equation with right side one in ratios of powers. The unknowns lie in a finite Cartesian power of the multiplicative group generated by the bases, hence a group of finite rank. By Evertse, Schlickewei and Schmidt \cite[Theorem 1.1]{ESS} only finitely many ratio tuples occur. If two bases occur, a ratio $b_i^j/b_{i'}^{j'}$ determines both exponents by multiplicative independence. Beyond a fixed cutoff each minimal subsum therefore uses just one base, exactly the cancellation required by product integration. This argument gives no uniform cutoff as the order grows. For pressure we count frequencies of all costs.

For the count itself allow arbitrary integer bases $b_i\ge2$, in any order. Group indices into classes $C$ by equality of some positive powers. Factoring into primes and taking the primitive exponent vector gives $b_i=r_C^{p_i}$ for $i\in C$, with integer $r_C\ge2$, $p_i\ge1$. The $r_C$ for different classes are pairwise multiplicatively independent. For a $d\times r$ real matrix $A$ with rows $A_i$ require
\begin{equation}\label{dio}
 \left|\sum_{i\in C}m_i A_i\right|\ge c(1+|m|)^{-\tau}
 \quad(0\ne m\in\Z^C)
\end{equation}
for every class, with $c>0$, $\tau\ge0$. Singleton classes require only a lower bound on each row norm.

Let $\omega_b(m)$ be the minimum of $\sum_{j\ge0}|a_j|$ over finite expressions $m=\sum_{j\ge0}a_jb^j$ with integer $a_j$. Let $W(m)=\sum_i\omega_{b_i}(m_i)$. Cost is subadditive, and shifting a digit string to higher places cannot increase it.
\begin{lemma}\label{lem:strip}
There is $C_0$ depending only on the bases such that for fixed $D,H>0$,
\[
 \#\{m\in\Z^d:|m|_\infty\le e^{DM},\ |A^\top m-y|\le H,\ W(m)\le w\}
 \le \exp(C_0w+o(M)).
\]
The error is uniform in $y\in\R^r$, $w\ge0$ and bounded $A$ with common constants in \eqref{dio}.
\end{lemma}

\begin{proof}
\emph{Weights.} Substituting powers gives $\omega_{r_C}(m_i)\le\omega_{b_i}(m_i)$. In a minimizing signed base-$r_C$ word all digits have magnitude at most $r_C-1$, by carrying. The signed part below any place has absolute value less than that place. Its contribution to the next ordinary block is a carry $0$ or $-1$, even if the signed expression continues above the last recorded ordinary digit.

Fix a block length $L$ and write $B_C'=r_C^L$. Give the ordinary digit $a\in\{0,\ldots,B_C'-1\}$ the least signed cost $e_C(a)$ of $L$ digits with either incoming carry giving $a$ modulo $B_C'$. The sum of these costs over the ordinary blocks of $|m_i|$ is at most $\omega_{b_i}(m_i)$. Set
\[
 \pi_C(a)=Z_C^{-1}\exp(-C_0e_C(a)),\qquad
 Z_C\le2\left(1+2\sum_{k\ge1}e^{-C_0k}\right)^L
\]
where $Z_C$ normalizes the distribution. The bound sums over all signed digits and both carries. Its largest digit probability is $1/Z_C$ since $e_C(0)=0$. Choose $C_0$ large, then $L$ large, so
\[
 0<s=\sum_C |C|\log Z_C/\log B_C'<1 .
\]
Let $\rho_*$ be the product law on $[0,1]^d$ with independent fractional digits of law $\pi_C$ in base $B_C'$ on each coordinate of $C$.

\emph{Fixed-matrix estimate.} For $0<\varepsilon<s$ we prove
\begin{equation}\label{tube}
 \rho_*\{z: |A^\top z-y|\le \rho\}\le K_\varepsilon \rho^{s-\varepsilon}
 \qquad(0<\rho\le1).
\end{equation}
First fix $A$. Choose a linear functional $\lambda$ of norm at most one on $\R^r$ such that $a_C=(\lambda(A_i))_{i\in C}$ obeys
$|a_C\cdot m|\ge c'(1+|m|)^{-\tau'}$ off zero in each class. Indeed the excluded slab for random $\lambda$ in the unit ball has probability $O((1+|m|)^{\tau-\tau'})$ at threshold $(1+|m|)^{-\tau'}$. Take $\tau'>\tau+d+1$, exclude the countably many exact zeros and apply Borel--Cantelli, decreasing $c'$ for finitely many exceptions. Projected class words of equal length $n$ have separation at least $\exp(-Kn)$ for some $K$, by clearing the denominator $(B_C')^n$ and using uniqueness of fixed-length words.

Number the classes $C_1,\ldots,C_u$ in increasing order of $t_j=\log B_{C_j}'$. Abbreviate $B_{C_j}'$ by $B'_j$ and $a_{C_j}$ by $a_j$. If $u>1$, put $\theta_j=t_1/t_j$ for $j>1$ and let $X$ be the closed subgroup generated by $\theta$ in $\T^{u-1}$. Translation by $\theta$ is uniquely ergodic with Haar law (invariance extends by density), and each coordinate has uniform marginal. At phase $x$, represented in $[0,1)^{u-1}$, use the digit law of
\[
 a_1\cdot D_1/B'_1+
 \sum_{j>1:\ x_j\ge 1-\theta_j} e^{t_jx_j}a_j\cdot D_j/B'_j ,
\]
where the $D_j$ are independent class digit vectors. Use independent draws along the translation and contraction $e^{-t_1}$. At time $n$ the factor $e^{-nt_1+t_j\{x_j+n\theta_j\}}$ equals $e^{t_jx_j}(B'_j)^{-\lfloor x_j+n\theta_j\rfloor}$. On steps immediately preceding a wrap the floors run once through $0,1,\ldots$. Thus at phase zero the infinite sum has precisely the scalar projected law. At other phases the individual class contributions are multiplied by $e^{t_jx_j}$ for $j>1$. These laws have uniformly bounded supports, are weakly continuous off the coordinate cuts and are nonatomic by an independent nonzero coordinate in class one. The digit law has bounded atom count and is almost everywhere continuous, with locally stable atom count away from the cuts and collisions considered next.

\emph{Separation on the phase group.} The identity component of a closed subgroup of a finite torus is a subtorus with rational tangent space $V$ and finite component group (equivalently use integer characters annihilating the subgroup and Smith normal form). Each coordinate is nonzero on $V$, since its group projection is infinite. Choose a rational $v\in V$ avoiding the coordinate hyperplanes. Then $0,t_2v_2,\ldots,t_uv_u$ are distinct by pairwise irrationality. At a fixed phase, the difference of distinct raw words through $n$ steps has the form
\[
 d_1+\sum_{j>1}e^{t_jx_j}d_j
\]
with $d_j$ projected word differences of equal lengths at most $n$ within each class. Across all phases there are $\exp(O(n))$ possible tuples, and some $|d_j|\ge e^{-Kn}$.

For each nonzero tuple average over $x+tv$ modulo one, $0\le t\le1$, using Haar invariance. Between the boundedly many wraps this is an exponential polynomial with the distinct rates above. Divide by $\max_j|d_j|$. Vandermonde inversion gives a uniform positive lower bound for the maximum of the absolute derivatives of orders $0,\ldots,u-1$ at each point, since the exponential multipliers are bounded above and below. Derivatives through order $u$ are bounded. Subdivide into boundedly many intervals on each of which one derivative stays bounded away from zero. For a derivative of order $a\ge1$, a sublevel set at height $\delta$ of length $l$ contains $a+1$ points mutually separated by at least $l/(2a+2)$. The divided difference and mean value theorem give $l^a\ll\delta$. Order zero excludes sufficiently small heights. Consequently the measure at original height $e^{-Rn}$ is $O(e^{-(R-K)n/(u-1)})$. Summing over \emph{all} nonzero tuples and then $n$ for large $R$ proves almost everywhere exponential separation, even if admissibility varies along the segment. A single-step collision would persist by identical continuations, so these too are absent almost everywhere.

These are the hypotheses of Shmerkin \cite[Definitions 1.9--1.10, Theorem 1.11]{Sh}. For one class use the point model with the class separation already proved. By his all-phase conclusion (1.6), at phase zero the scalar $L^a$ dimension for $1<a<\infty$ is
\[
 \min\left(1,\sum_C\frac{-|C|\log\sum_j\pi_C(j)^a}{(a-1)\log B_C'}\right).
\]
Indeed the digit log moments add almost everywhere with activation frequencies $1,\theta_2,\ldots,\theta_u$. As $a\to\infty$ this tends to $s$. Each dyadic interval mass is bounded by the $a$th root of the sum of the $a$th powers at that scale. Choose $a$ large, allowing for the factor $1-1/a$ in the exponent, then pass to fine scales. Covering an arbitrary interval by boundedly many comparable dyadic intervals gives \eqref{tube} for fixed $A$ by scalar projection.

\emph{Uniformity.} Take the compact closure of the matrix family and enlarge it by independent row signs and class scalings $\lambda_C\in[1,B_C']$. Condition \eqref{dio} persists. Write the resulting maps as $\sum_C\lambda_C H_C z_C$ with $H_C$ the signed original class maps. At first-class depth $p\ge1$ take depth
\[
 n_C=\left\lfloor\log_{B_C'}\big((B'_1)^p\lambda_C\big)\right\rfloor
\]
for other classes and $n_{C_1}=p$. Every image cylinder has diameter at most $K_0(B'_1)^{-p}$ uniformly. Removing prefixes and multiplying by $(B'_1)^p$ returns to the enlarged family, with factors $\lambda_C(B'_1)^p(B_C')^{-n_C}$ and independent tails.

For each fixed matrix $A$ therein choose $p$ so large that every tube of radius $(K_0+2)(B'_1)^{-p}$ has mass at most $(B'_1)^{-p(s-\varepsilon)}$, by the fixed estimate with loss $\varepsilon/2$. For $A'$ within $(B'_1)^{-p}/(1+\sqrt d)$ take depths using $A'$. Every cylinder meeting an $A'$-tube of radius at most $(B'_1)^{-p}$ lies in the larger $A$-tube. Thus a finite open subcover gives a common bound $P$ on a usable $p$. At accumulated first depth $j$, refine meeting cylinders while $(B'_1)^j\rho\le(B'_1)^{-P}$. The sum of their probabilities weighted by $(B'_1)^{j(s-\varepsilon)}$ cannot increase. Every leaf has $j>\log_{B'_1}(1/\rho)-P$. This proves \eqref{tube} uniformly, with no common choice of scalar functional required.

Finally set $R=e^{DM}+1$ and encode $|m_i|$ in $J_C=\lceil\log_{B_C'}R\rceil$ ordinary blocks, leading zeros allowed. As a fractional prefix this represents $|m_i|(B_C')^{-J_C}$. For each sign pattern multiply the signed class matrix by $(B_C')^{J_C}/R$. The entire cylinder of a counted tuple maps within $O(1/R)$ of $y/R$ and has probability at least
\[
 e^{-C_0w}\prod_C Z_C^{-|C|J_C}\gg e^{-C_0w}R^{-s}.
\]
These are disjoint digit events before projection. Divide \eqref{tube} by this lower bound, sum over signs, then let $M\to\infty$ followed by $\varepsilon\downarrow0$. This proves the lemma.
\end{proof}

\paragraph{The two-base count from integer intersections.}
For two multiplicatively independent bases $p,q$ there is also a direct reduction to Glasscock, Moreira and Richter \cite[Definition 1.5, Proposition 3.6 and Theorem 4.3]{GMR}. Project onto a line on which both row projections stay bounded away from zero. One can take the bisector of the two unit row directions after changing one sign to make their angle acute or right. Absorb the signs of the integers into the coefficients.

For $b=p,q$ keep the ordinary base-$b^L$ digits of block cost at most $\delta L$. With either incoming carry, their number is bounded by
\[
 2\sum_{j\le\delta L}\binom Lj(2b-2)^j .
\]
Indeed at most $\delta L$ signed digits are nonzero. For small fixed $\delta>0$ and all large $L$ the two alphabet sizes have normalized logarithms (dividing by $L\log b$) summing to less than one, by the binomial bound. The corresponding sets of nonnegative integers are invariant under deletion of either end digit and have discrete dimensions at most these normalized logarithms by counting words.

Record and zero out the remaining blocks. The masks cost $\exp(O(1+M/L))$ choices and the values cost at most $\max(p,q)^{w/\delta}$ since there are at most $w/(\delta L)$ such blocks. For each record the strip gives boundedly many differences of floors of two affine images of the retained integers. Each floor has bounded multiplicity. Now (4.4) of \cite{GMR} gives $\exp(o_L(M))$ pairs for fixed $L$, uniformly in the translations and in the compact range of nonzero dilations, since $p^L,q^L$ are multiplicatively independent. Letting $M$ tend to infinity and then $L$ grow gives Lemma~\ref{lem:strip} in this case.

\section{Conditional log integrals and affine normalization}\label{sec:conditional}
We now build factors whose behavior under restriction to a common input can be controlled. The order of the coordinates in this section is arbitrary.

\subsection{Pressure conventions and one-coordinate integration}
For \eqref{ordinary} with continuous $F$, code by the product of the one-sided full digit shifts. Evaluation on the torus is continuous and at most $2^d$-to-one, and canonical terminating digits give a measurable equivariant lift. Invariant lifts preserve entropy, since the conditional uncertainty of an entire name over the factor is at most $d\log 2$. The same holds on prefixes. Entropy is upper semicontinuous on the shift as the infimum of normalized block entropies, hence on the torus by taking limits of lifts. On an $n$-cylinder the oscillation of $S_nF$ is $o(n)$ for continuous $F$ by summing its modulus of continuity at geometrically decreasing scales, and $O(1)$ for H\"older $F$. Each cylinder has Haar volume $\exp(-nB_d)$ up to boundary identifications. The usual full-shift pressure variational principle now gives \eqref{ordinary} (also \cite[Theorem 1.1]{BF} with ordinary weights). For H\"older $F$ the unique maximizing law is ergodic and pressure derivatives in H\"older directions integrate the test against it, by \cite[Theorems 1.2--1.3]{BF} with weights $(1,0)$. We give the local analytic estimates needed below.

Fix $i$ and put $S=T_{\le i-1}$, with the empty torus a point. In the transfer estimates $C^\gamma$ denotes the H\"older space, with the Lipschitz norm at $\gamma=1$. For $0<\gamma\le1$ and small complex $H\in C^\gamma(\T^i)$ define
\[
 a_n(H,u)=\log\int_\T
 \exp\left(\sum_{j<n}H(S^ju,T_i^jv)\right)\,dv,\qquad a_0=0
\]
with branch from zero. All sums indexed by $j<n$ begin at zero unless specified.
\begin{lemma}\label{lem:fiber}
For some $\gamma'>0$ there is an analytic map $\Psi_i$ to $C^{\gamma'}(\T^{i-1})$ with
\begin{align}
 \Psi_i(H,u)&=\lim_{n\to\infty}[a_n(H,u)-a_{n-1}(H,Su)],\label{left}\\
 a_n(H,u)&=S_n\Psi_i(H,u)+O(\norm H_{C^\gamma}).\label{fiber}
\end{align}
The logarithms exist on a common ball, the limit is geometric in the indicated norm and the error is uniform in $n,u$. For $i=1$ the output is scalar normalized pressure on real inputs.
\end{lemma}
\begin{proof}
Use the transfer $L_b f(y)=b^{-1}\sum_{bz=y} f(z)$ for $b=b_i$ and the fiber exponent $\beta=\gamma/2$. The H\"older seminorm contracts by $b^{-\beta}$ by pairing inverse images along a shortest displacement. On mean-zero functions it controls the sup norm. For inverse iteration of densities use
\[
 c_u(f)=\int e^{H(u,v)} f(v)\,dv,\qquad
 D_uf=L_b(e^{H(u,\cdot)} f)/c_u(f).
\]
On $\int f=1$, $[f]_\beta\le1$, we have $c_u=1+O(\delta)$ with $\delta=\norm H_{C^\gamma}$. Also $|c_u(f)-c_u(g)|\ll\delta[f-g]_\beta$ because the means agree. By the product inequality for seminorms, $[D_uf]_\beta\le b^{-\beta}(1+O(\delta))$ and
$[D_uf-D_ug]_\beta\le(b^{-\beta}+O(\delta))[f-g]_\beta$. Fix a small ball giving a contraction $\theta<1$. The changes in $D_uf$ and $\log c_u(f)$ when $u$ moves by $h$ are $O(\delta |h|^\beta)$ in fiber norm and absolute value, respectively. Indeed interpolate the sup bound $O(\delta |h|^\gamma)$ on the change in the fiber potential with its $C^\gamma$ bound $O(\delta)$.

Starting from $1$, sum the log normalizers along the successive updates $D_{S^ju}$. The transfer identity $L_b(f(g\circ T_i))=(L_b f)g$ proves this sum is $a_n$. Restarting from $1$ at any cut changes the subsequent sum by $O(\delta)$ since the density discrepancy decays geometrically. The difference between successive approximants in \eqref{left} is the difference between the last log normalizers with and without the first update. Its sup norm is $O(\delta\theta^{n-1})$. Its $C^\beta$ norm in the slow variable is at most $C\delta A^n$ for a fixed $A>1$, by the displacement estimate, contraction and the Lipschitz bound for $S^j$. Interpolation gives summable geometric bounds at any $\gamma'=\xi\beta$ with $0<\xi<1$ small enough that $\theta^{1-\xi}A^\xi<1$. The approximants are analytic (finite products, integration and local logarithms, or the above recursion), so their uniform limit in this norm is analytic. Telescoping the finite approximants and summing their errors proves \eqref{fiber}.

We record also that any consecutive product of the \emph{linear} transfers $L_b(e^{H(S^ju,\cdot)}\,\cdot\,)$ divided by the exponential of its sum of $\Psi_i$ has bounded operator norm on $C^\beta$. On the affine ball this follows from the restart estimate and the bounded terminal density. An arbitrary vector of norm at most one is a bounded linear combination of $1$ and a vector in that ball, by subtracting its mean and adding $1$. This proves the assertion, uniformly for every subinterval.
\end{proof}

For later use, ordinary product transfer $L$ averages all inverse branches. On mean-zero $C^\gamma$ its powers are $O((\min b_i)^{-n\gamma})$ by the same pairing. For complex $F$ in a small ball, $L(e^F\,\cdot\,)$ has a simple eigenvalue $\lambda(F)$ near one and all other spectrum in a disk of radius strictly below $|\lambda|$. Indeed take disjoint circles around zero and one enclosing the two spectral parts with this modulus separation. The resolvent outside the disks persists by a Neumann series, and the contour projection near one stays rank one by norm continuity. The other contour bounds the normalized remainder exponentially. Thus normalized powers are uniformly bounded, and
\begin{equation}\label{linear}
 \int\exp(S_nF)\,du=\lambda(F)^n(1+O(\norm F_{C^\gamma}))
\end{equation}
uniformly, since the quotient is bounded and analytic on a larger small ball and equals one at zero. This proves the ordinary analyticity and gives nonvanishing for small potentials. On the real ball $\log\lambda=P_T$.

\subsection{Grading by signed cost}
Choose exponents $\gamma_d=1,\gamma_{d-1},\ldots,\gamma_1>0$ successively as in Lemma~\ref{lem:fiber}, decreasing them if necessary. A potential on the first $i$ coordinates will be the value at $\zeta=1$ of a path analytic for $|\zeta|<R_0$, bounded there by a small constant in $C^{\gamma_i}$, vanishing at zero and real on the real axis. Its Taylor coefficient at degree $j$ must have Fourier support in $W(m)\le j$, using just these coordinates. We call this the grading condition. Write $\|H\|_{i,*}=\sup_{|\zeta|<R_0}\|H(\zeta)\|_{C^{\gamma_i}}$ for the path norm. Smallness of $H(1)$ alone gives no such bound.

For $F$ initially smooth one such path multiplies $\widehat F(m)$ by $\zeta^{\max(1,W(m))}$. The path is small even in Lipschitz norm if
\[
 \sum_m|\widehat F(m)|(1+|m|)R_0^{\max(1,W(m))}\quad\text{is small}.
\]
Since $\omega_b(a)\le(b-1)(1+\log_b(1+|a|))$, integration by parts gives this for small $C^k$ norm with, for example,
\begin{equation}\label{kchoice}
 k>d+2+(\log R_0)\sum_i(b_i-1)/\log b_i.
\end{equation}
The grading survives sums, products and iterates, by subadditivity and the shift property. For coefficients with infinite Fourier support, first approximate each coefficient uniformly by product Fej\'er means before multiplying. Freezing some coordinates simply drops their frequency entries and cannot increase the cost. Integration deletes frequencies, and formal logarithms about $1$ and exponentials about zero preserve the support bound degree by degree. Hence \eqref{left} preserves it by Cauchy coefficient extraction. This explains the need for a graded path even when subsequent real potentials are only H\"older.

\subsection{Affine integrals}
We use two forms of a factor $f_\zeta$ on $\T^d$ for a large scale $M$.
\begin{enumerate}
\item The coupled factor $\exp(S_nF)/\int\exp(S_nF)$, $n\le K M$, with a small graded $F$.
\item A product of functions of the individual coordinates $v_i$. For each $i$ partition $[0,n_i)$, $n_i\le KM$, into a bounded number of consecutive integer intervals $[a,a+l)$. Each contributes
\begin{equation}\label{factor}
 \exp\left(\sum_{j<l}H_i(S^ju,T_i^{a+j}v_i)
       -\sum_{j<l}\Psi_i(H_i,S^ju)\right),\qquad S=T_{\le i-1},
\end{equation}
where $H_i$ is small and graded, and $u$ is an arbitrary deterministic slow input. These data may change at cuts. In particular a potential depending only on $v_i$ has scalar $\Psi_i=P_{T_i}$ on the real axis.
\end{enumerate}
The dependence on $\zeta$ is suppressed on the right. We allow zero lengths and fixed $K$ and cut bound.

\begin{lemma}[Affine normalization]\label{lem:affine}
For $R_0$ sufficiently large depending only on the bases, and small enough path bounds, both forms satisfy
\begin{equation}\label{affine}
 \log\int_{[0,1]^r} f_1(Ax+y)\,dx=o(M)
\end{equation}
uniformly in all indicated data, translations $y$ and bounded matrices with common \eqref{dio}.
\end{lemma}
\begin{proof}
Throughout the grading disk,
\begin{equation}\label{insert}
 |\widehat f_\zeta(m)|\le K_1K_2^{W(m)}.
\end{equation}
Write $e(-m\cdot v)$ as a product of characters of the iterates using minimizing signed digits, of absolute values at most $b_i-1$. Insert each multiplier immediately before its transfer, by the transfer identity in Lemma~\ref{lem:fiber}. Beyond the last tilt continue with ordinary transfers. There are at most $W(m)$ nonidentity times and their multiplier norms are bounded. The intervening normalized stretches have bounded norms by \eqref{linear} and its power estimate or by the linear bound in Lemma~\ref{lem:fiber}. For \eqref{factor} work one coordinate at a time. There is a fixed cost per cut absorbed in $K_1$, while $K_2$ depends only on the bases and chosen exponents, independently of $R_0$ and Fourier support.

The coefficient vanishes to order at least $W(m)$ by grading, also after fixing the unused slow arguments or dividing by a scalar analytic unit. Choose $R_0$ with $4K_2/R_0\le e^{-C_0-2}$. Schwarz's lemma gives
$|\widehat f_\zeta(m)|\le K_1 e^{-(C_0+2)W(m)}$ on $|\zeta|\le4$. For some fixed $\beta'>0$, $\norm{f_\zeta}_{C^{\beta'}}\le \exp(CM)$ there, by geometric expansion of the arguments and the $O(M)$ bounds on the logarithms. A product Fej\'er mean of degree $\lfloor\exp(DM)\rfloor$ in each coordinate has sup error $O(\exp(CM-\beta''DM))$ for any $0<\beta''<\min(1,\beta')$. Indeed the kernel moment at that exponent is $O(N^{-\beta''})$ by integrating $\min(N,C/(Nt^2))$, and one telescopes over coordinates. Take $D$ sufficiently large.

Integrate against a fixed smooth nonnegative compactly supported bump $\chi$ in $\R^r$. Each mode costs at most a constant times $(1+|A^\top m|)^{-r-1}$ by integration by parts. Group the truncated modes by unit cubes about lattice points in $\R^r$ and integer cost. Lemma~\ref{lem:strip} makes the sum over costs converge after removal of $\exp(o(M))$, and the lattice weights are summable. Thus
\[
 g(\zeta)=\int\chi(x) f_\zeta(Ax+y)\,dx
 \quad\text{satisfies}\quad \sup_{|\zeta|\le4}|g(\zeta)|\le\exp(o(M)).
\]
A majorant of the unit cube gives the upper bound in \eqref{affine}.

For the lower bound choose $0\le\chi\le1$ supported in the interior with $g(0)=\int\chi>0$. The pointwise analytic exponents defining $f_\zeta$ are $O(M)$, so Cauchy's estimate and real positivity give $|(\log g)'|\ll M$ on $[0,4/3]$. If $g(1)$ incurred exponential loss along a subsequence, $g\le e^{-cM}$ on a fixed interval $I\subset(0,4/3)$ about one for some $c>0$. Interpolate $g$ at $j+1$ equidistant nodes of $I$. At zero the polynomial is bounded by $e^{-cM}K_I^j$ since the absolute nodal denominators are $(|I|/j)^j l!(j-l)!$, $0\le l\le j$. The contour formula for the remainder on $|\zeta|=4$ bounds it by $\exp(o(M))2^{-j-1}$, since each nodal ratio is at most $(4/3)/(4-4/3)$. Taking $j$ a sufficiently small positive fraction of $M$ contradicts $g(0)>0$. The argument applies to any sequence of the allowed data, proving uniformity.
\end{proof}

\subsection{What slicing alone gives for two bases}\label{sec:alternative}
Here take two multiplicatively independent bases $p<q$ and one parameter, with both affine speeds bounded above and away from zero in absolute value. We give a direct reduction of the \emph{upper} bound for products of \eqref{factor}. It also explains why the two directions of Lemma~\ref{lem:affine} play different roles.

Block each base $b=p,q$ in lengths $L$, using $B=b^L$. In each block of a real factor the log density has bounded oscillation on its digit cylinders by H\"older continuity and geometric summation. Its integral is bounded above and below by constants by \eqref{fiber}, also after splitting at any of the boundedly many cuts. For a block weight $g$ in its own initial coordinate, put $p_a=(\int_{a/B}^{(a+1)/B}g\,dv)/(\int_\T g\,dv)$. On digit $a$ we have $g\le e^{O(1)} Bp_a$, so the product is bounded by an independent block density times $\exp(O(1))$ per block. Incomplete blocks cost $\exp(O(L))$ in total at the ends and cuts, or can be padded by zero weights. The resulting digit distributions can vary from block to block. For path size $\delta$ each probability is at most $B^{-1}e^{C\delta L}$ and hence at most $1/M_b$ for $M_b=\lfloor B^{3/4}\rfloor$ after shrinking $\delta$. Every such law is a mixture of uniform laws on $M_b$ digits. Indeed a vertex of the capped probability simplex cannot have two intermediate entries, and exactly one is impossible by summation.

Pad with uniform digits to comparable final mesh $\rho$ in the two bases, with $|\log\rho|=O(M+L)$. By linearity it suffices to use arbitrary sequences of alphabets of the fixed sizes $M_b$. Put $s_b=\log M_b/\log B$ and $s'=s_p+s_q-1>0$ for $L$ large. For each pair of infinite alphabet sequences, Algom \cite[Theorem 1.7(1)]{AS} bounds the upper box dimension of every nonprincipal line slice by $s'$. Use all alphabets of the indicated sizes as the two finite lists, putting the larger radix first. Both lists consist of proper alphabets.

Here is the uniform finite-scale passage. Write $P=p^L,Q'=q^L$. Enlarge the slope range to $a_0'\le|a|\le a_1'$ with $a_1'\ge Q'a_0'$. At depth $k$ in the first base take second depth $l=\lfloor\log_{Q'}(P^ka_1'/|a|)\rfloor$. The grid sides are comparable and the new slope $a(Q')^l/P^k$ stays in range. For each fixed pair of sequences and line the number of compact cylinder products meeting the exact line is at most $P^{k(s'+\eta)}$ for all sufficiently large $k$, for any $\eta>0$, simultaneously for all $l$ in the bounded band allowed by the slope range. Indeed each comparable grid ball meets boundedly many rectangles. At a selected depth all missed compact products stay missed for nearby sequences and lines and small positive thickening, by continuity in the digit sequences. Compactness (intercepts meeting a fixed neighborhood of the unit square suffice) gives bounded usable depths and a uniform tolerance. Iterate after shifting the two sequences. Vertical magnification after accumulated depth $j$ is at most $(a_1'/a_0')P^j$ by slope telescoping. Stop a fixed number of scales before $\rho$ to respect the tolerance for an initial $O_L(\rho)$ thickening. The bounded overshoot and the branching estimate give $O_{L,\eta}(\rho^{-s'-\eta})$ pairs at final mesh. Finite words can be extended by any allowed alphabets since a meeting rectangle is within its diameter of such an extension.

Each pair has density $O_L(\rho^{s_p+s_q-2})$ and meets a parameter interval of length $O_L(\rho)$, allowing boundedly many translates of the unit square. Thus the integral is $O_{L,\eta}(\rho^{-\eta})$ times $\exp(O(M/L+L))$. Let $M$ grow, then $\eta$ decrease and finally $L$ grow. This gives the real upper bound. In the construction below, an upper bound on the parent integral gives a lower bound on normalized cell masses, sufficient for upper dimension estimates by counting heavy cells. Realizing a specified law also requires control of the opposite inequality.

One special case gives a lower bound directly. If $F$ is a real trigonometric polynomial with nonnegative Fourier coefficients, the same holds for the coefficients of $\exp(S_nF)$ by its power series. Integration on the full untranslated diagonal retains all modes whose entries sum to zero, including the product zero mode. Thus the diagonal integral dominates the product integral for each $n$. Translations introduce phases, so this argument gives no uniform lower bound.

\section{Constructing measures on a prescribed patch}\label{sec:tree}
Return to the strictly ordered independent bases of Section~\ref{sec:start}. For each tuple of sufficiently small graded paths $H_i$ on the first $i$ coordinates write, at grading parameter one,
\[
 U_i=H_i-\Psi_i(H_i),\qquad L_i=\sum_{j\le i}U_j,\qquad L=L_d.
\]
All lower-dimensional functions are pulled back by projection. We specify the common neighborhood used in the recursion. With the exponents fixed first, the transfer bounds fix $K_2$ in \eqref{insert}, so we can now fix a single disk radius $R_0$ as in Lemma~\ref{lem:affine}. On smaller concentric potential balls, Cauchy's estimate for the analytic maps of Lemma~\ref{lem:fiber} gives, for some $C\ge1$,
\[
 \|\Psi_i(H')-\Psi_i(H)\|_{i-1,*}\le C\|H'-H\|_{i,*},
\]
where level zero uses the scalar sup norm. This follows pointwise in $\zeta$ and costs no disk radius. Choose $\delta>0$ so that path norms up to $2\delta$ are admissible at each level, including for the ordinary pressure of $L$ in the smallest exponent. Since $\Psi_i(0)=0$, starting with norm at most $\delta C^{-d}$ suffices for both the ordinary recursion and \eqref{R}, whose multipliers are at most one. For general tuples we take each norm at most $\delta$ and reserve the remaining margin for perturbations.

\begin{lemma}\label{lem:entropy}
$P_{T_{\le i}}(L_i)=0$, and the equilibrium $\mu$ of $L$ projects to the equilibrium of $L_i$. For every $\eta\in\cM(T)$,
\begin{equation}\label{inc}
 \int U_i\,d\eta\le\log b_i-h_i(\eta)+h_{i-1}(\eta),
\end{equation}
with equality for $\mu$.
\end{lemma}
\begin{proof}
Integrate the fastest variable first. By \eqref{fiber} each removed factor changes the integral by bounded multiplicative factors independent of length and the remaining inputs. This still holds with an arbitrary continuous prefix potential added. Differentiating the resulting pressure identity for prefix tests proves the projection assertion. Subtract adjacent equilibrium identities to get equality in \eqref{inc}. For the inequality, add any continuous slower test $g$ to $U_i$. The pressure is the slower pressure of $g$. The infimum of $P_{T_{\le i-1}}(g)-\int g\,d\eta$ equals $h_{i-1}(\eta)-B_{i-1}$ by separating the closed convex hypograph of upper semicontinuous affine entropy on invariant laws from a point immediately above it. Use \eqref{ordinary} for $U_i+g$ and take this infimum.
\end{proof}

Rescale $Q$ to the unit cube, and let $Q_n$ denote a grid cell of side $b_d^{-n}$. Write
\[
 m_i(n)=\lfloor w_i n\rfloor,\quad m_{d+1}(n)=0,\qquad
 \mathcal E_n(x)=\frac1n\sum_{j<n}\delta_{T^j\phi(x)} .
\]
A schedule assigns a tuple to each integer orbit time $j$, constant on a bounded number of consecutive pieces on each interval $[2^a,2^{a+1})$. The tuple at zero is arbitrary. Denote its functions by $U_{i,j}$, and its equilibrium by $\mu_j$.

\begin{proposition}[Cell probabilities and realization]\label{prop:tree}
There is a probability $\nu$ on $Q$, positive on each open part and giving zero mass to grid boundaries, such that for every cell and every $x$ of its closure,
\begin{equation}\label{tree}
 \log\nu(Q_n)=-rn\ell+\sum_{i=1}^d\sum_{j<m_i(n)} U_{i,j}(T^j\phi(x))+o(n).
\end{equation}
The error is uniform over schedules with common path and piece bounds and maps with common bounds \eqref{grad} and gradient modulus. For a fixed schedule from a compact family of tuples, almost surely for every continuous test $D$, on each constant piece starting at $a$ in $[2^h,2^{h+1})$ and uniformly for all prefix endpoints $b$ of that piece,
\begin{equation}\label{typ}
 \sum_{j=a}^{b-1}D(T^j\phi(x))=(b-a)\int D\,d\mu_a+o(2^h).
\end{equation}
This also holds uniformly over compact sets of tests in the sup norm.
\end{proposition}
\begin{proof}
\emph{One refinement.} Let $\Omega$ be a common modulus of the gradients. Starting uniformly at a fixed large depth, take steps $M\to N=M+k$ with
\[
 k\to\infty,\qquad k=o(M),\qquad b_d^k\Omega(\sqrt r\,b_d^{-M})\to0.
\]
For example take the integer part of the minimum of $\sqrt M$ and $-\tfrac12\log_{b_d}\Omega(\sqrt r\,b_d^{-M})$, interpreting the latter as infinity at zero. On a parent $Q_M$ use normalized volume reweighted by
\begin{equation}\label{step}
 \exp\left(\sum_i\sum_{m_i(M)\le j<m_i(N)} U_{i,j}(T^j\phi(x))\right).
\end{equation}
Divide the integral on each child by the parent integral. Intermediate prefix probabilities are obtained by summation. This defines a probability on digit strings.

Write $x=x_0+b_d^{-M}y$ in the parent. For factor $i$ freeze coordinates $l<i$ at $\phi_l(x_0)$ before iteration. With $\gamma_*>0$ a common lower exponent for the $U_i$, the summed error in the exponent is
\[
 O\left((b_{i-1}^{w_i(M+k)}b_d^{-M})^{\gamma_*}\right)=o(1)\quad(i>1)
\]
by geometric summation and strict order. Linearize the $i$th coordinate at $x_0$. Its start phase is arbitrary and its new row is
\[
 A_i=b_i^{m_i(M)}b_d^{-M}\nabla\phi_i(x_0).
\]
The factor multiplying the gradient belongs to $[1/b_i,1]$. The summed linearization error is $O((b_d^k\Omega(\sqrt r\,b_d^{-M}))^{\gamma_*})=o(1)$. For the piece beginning at time $j_0$, take $u=T_{\le i-1}^{j_0}\phi_{\le i-1}(x_0)$ and $a=j_0-m_i(M)$ in \eqref{factor}. The lengths are $O(k)$ and each coordinate meets at most two dyadic time intervals for large $M$, since $k=o(M)$. By Lemma~\ref{lem:affine} at scale $k$, the log parent normalizer is $o(k)$ uniformly.

On a full child the oscillation of the log weight is $O(1)$ by summing powers of the coordinate displacements up to the corresponding horizons. Its conditional log probability is therefore $-rk\ell$ plus the exponent in \eqref{step} at any point of the child closure, up to $o(k)$. For an incomplete final step the log density and the omitted sums cost $O(k)=o(M)$. Completed steps contribute total error $o(n)$, and the intervals telescope, proving \eqref{tree} for digit events. On each large step the density relative to uniform is bounded by $\exp(C\delta k)$ for path size $\delta$. Shrink $\delta$ so $C\delta<\ell$. Prescribing all $k$ new digits of one parameter coordinate then costs probability at most $e^{C\delta k} b_d^{-k}$. No fixed coordinate string has positive mass. This applies to both expansions at a grid point and proves the asserted boundary property after projection.

\emph{Comparison at every prefix.} Fix a real trigonometric test $D$ with the grading above. On $[a,b)$ add $\varepsilon D$ to $H_d$, with $\varepsilon$ small relative to this particular graded test. Working downward, add $\Delta\Psi_{i+1}=\Psi_{i+1}(H'_{i+1})-\Psi_{i+1}(H_{i+1})$ to $H_i$. On the common disk, induction gives
\[
 \|H_i'-H_i\|_{i,*}\le C^{d-i}|\varepsilon|\,\|D\|_{d,*}.
\]
Thus $C^d|\varepsilon|\|D\|_{d,*}\le\delta$ works for either sign and every choice of endpoints. Evaluating at one gives
\[
 \Delta L=\varepsilon D-\Delta\Psi_1,\qquad
 \Delta\Psi_1=P_T(L+\varepsilon D)
  =\varepsilon\int D\,d\mu_a+O_D(\varepsilon^2)
\]
by telescoping, Lemma~\ref{lem:entropy} and the local analytic estimate \eqref{linear}. All changes are present in \eqref{tree} at depth $b$ since $m_i(b)\ge b$. The perturbation introduces at most two new cuts, so the error remains uniform as $b$ varies. Hence for the modified law $\nu'$ the log probability ratio on $Q_b(x)$ is
\[
 \varepsilon\sum_{j=a}^{b-1}D(T^j\phi(x))-(b-a)P_T(L+\varepsilon D)+o(b).
\]
For any $\xi>0$ the probability under $\nu$ of this ratio in logarithms exceeding $\xi b$ is at most $e^{-\xi b}$ by summing over disjoint depth-$b$ cells. This remains true when the comparison depends on $b$. Sum over endpoints and the boundedly many pieces, and apply Borel--Cantelli for countably many $\xi\downarrow0$. First let $b$ grow at fixed $\varepsilon$, then take $\varepsilon\to0$ through countable sequences of both signs. This proves \eqref{typ} for a countable dense collection of tests. Uniform approximation and finite nets finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:press}]
Use ordinary recursion $H_d=F$, $H_i=\Psi_{i+1}(H_{i+1})$ for $i<d$. Then $L=F-P_T(F)$ by telescoping and Lemma~\ref{lem:entropy}. For each $n$ use this tuple up to time $n$ and zero thereafter. At depth $n$ every coordinate contributes just through time $n$, so \eqref{tree} gives
$\nu(Q_n)=b_d^{-rn}\exp(S_nF(\phi(x))-nP_T(F)+o(n))$ throughout each cell. Integrate and sum, using the uniform errors. This proves \eqref{mainpress}, including the stated uniformity. Analyticity follows from \eqref{linear}.
\end{proof}

\section{Entropy optima and the two spectra}\label{sec:opt}

\subsection{Grid estimates and generic points}
We spell out how the information $J_n(x)=-\log\nu(Q_n(x))/(n\ell)$ gives metric bounds. We use the characterization of packing dimension by the infimum, over countable covers, of the supremum of upper box dimensions \cite[Proposition 4.1]{Reeve}. If $J_n\le s$ infinitely often throughout a set, there are at most $b_d^{ns}$ eligible cells at each $n$, giving Hausdorff dimension at most $s$ by a limsup cover. An eventual inequality gives packing dimension at most $s$ by splitting according to the eventual threshold. The latter count allows a different probability at each depth, or a fixed finite list. For the reverse bounds suppose the set has full $\nu$-measure. If $\liminf J_n\ge s$ almost surely, restrict to a positive-mass subset with common eventual threshold for $J_n\ge s-\varepsilon$. A ball of radius $b_d^{-n}$ meets boundedly many grid cells, giving the Hausdorff lower bound by mass distribution. If $\limsup J_n\ge s$ almost surely, a set of upper box dimension less than $t<s$ meets $O(b_d^{nt})$ cells. For $t<t'<s$ its points lying infinitely often in cells of mass at most $b_d^{-nt'}$ are null by summation. This excludes any countable cover with supremum of upper box dimensions below $s$. The lower bounds localize to open parts of positive mass.

For a constant tuple, summing \eqref{typ} over dyadic time intervals proves genericity for $\mu$ almost surely. On \emph{every} generic input \eqref{tree} and \eqref{inc} give
\begin{equation}\label{dimlaw}
 \lim_n J_n=r-\ell^{-1}\sum_i w_i\int U_i\,d\mu
 =r-d+\ell^{-1}\sum_i c_i h_i(\mu)=:\mathcal D(\mu).
\end{equation}
Thus the generic set has both dimensions $\mathcal D(\mu)$ in every open part.

\begin{corollary}\label{cor:cluster}
Let $K$ be a nonempty compact connected subset of the equilibrium laws arising from a compact family of admissible tuples (in the uniform path norms above). The set of inputs with weak accumulation set of $\mathcal E_n(x)$ exactly $K$ has Hausdorff and packing dimensions $\min_K\mathcal D$ and $\max_K\mathcal D$, respectively, in each open part.
\end{corollary}
\begin{proof}
The law varies continuously by uniqueness and upper semicontinuity of entropy. Each prefix entropy is continuous on the compact image by \eqref{inc} with equality, taking subsequences of representatives. Choose $\mu_h$ in $K$ with accumulation set $K$ and successive distances tending to zero in a convex weak metric (a summable weighted sum of differences on bounded tests). Visit finer finite nets, joining them by chains of decreasing mesh in $K$, possible since chain components for a fixed mesh are relatively open and closed. Choose representatives for $\mu_h$ on $[2^h,2^{h+1})$. By \eqref{typ}, throughout that interval $\mathcal E_n(x)$ is almost surely $o(1)$ from $\mu_h$. Indeed any fixed number of preceding intervals has asymptotically the same law, and the rest have geometrically small total weight. Each $m_i(n)$ is boundedly many intervals ahead. Apply \eqref{typ} to the compact families of $U_i$ and sum the errors geometrically as before. The averages of their integrals equal the corresponding averages of the entropy increments in \eqref{inc}, so $J_n=\mathcal D(\mu_h)+o(1)$. This proves both lower bounds.

For any input with the required accumulation set, if $\mathcal E_n\to\mu$ on a subsequence and $\mathcal E_{m_i(n)}\to\rho$ there, then for $w_i>1$,
$\rho=w_i^{-1}\mu+(1-w_i^{-1})\tau$ for an invariant limit $\tau$ of the tails after further extraction. Every member of $K$ is ergodic, hence $\rho=\mu$. This holds simultaneously for the finitely many horizons. For a fixed $\mu\in K$ the constant tuple probability therefore gives $J_n\to\mathcal D(\mu)$ along subsequences approaching $\mu$. This gives the Hausdorff upper bound. For packing, a neighborhood of each diagonal tuple $(\mu,\ldots,\mu)$ gives $J_n\le\max_K\mathcal D+\varepsilon$ for that probability at large $n$, by \eqref{tree}. Finitely many such neighborhoods suffice, and eventually all horizon tuples lie in their union. Apply the grid counts.
\end{proof}

\subsection{Weighted pressure and the prefix constraints}
Center $G$ at Haar and quotient its linear span by continuous coboundaries. Choose a basis adapted to the increasing subspaces of combinations cohomologous to functions of the first $i$ coordinates. Let $G_i$ denote the new group at step $i$ and $G_{\le i}$ the groups through $i$, using $G$ and $z$ henceforth in these reduced coordinates. The representatives of $G_i$ can be taken $C^k$ on the first $i$ coordinates by averaging over faster coordinates. This averaging $E_i$ commutes with pullback by $T$, so the cohomology equation shows the representative differs by a coboundary. Set $E_0$ equal to Haar averaging. Empty groups need no inversion and the pressure cost of an empty prefix is zero.

For $F=t\cdot G$ near zero put
\begin{equation}\label{R}
 H_d=F,\qquad H_i=\frac{w_{i+1}}{w_i}\Psi_{i+1}(H_{i+1})\ (i<d),
 \qquad R(t)=w_1\Psi_1(H_1).
\end{equation}
This time $\sum_i w_iU_i=F-R(t)$, so \eqref{inc} gives
\begin{equation}\label{varR}
 R(t)=\max_{\eta\in\cM(T)}
 \left(\int F\,d\eta+\sum_i c_i h_i(\eta)-d\ell\right),
\end{equation}
attained at the law of this tuple. $R$ is analytic by Lemma~\ref{lem:fiber}, and the maximizing law has means $\nabla R(t)$ by the supporting-plane inequality. Write
\[
 P_i(s)=P_{T_{\le i}}(s\cdot G_{\le i}),\qquad
 I_A(y)=t\cdot y-A(t),\quad \nabla A(t)=y
\]
for $A=R,P_i$ at the small solution. These are the ordinary convex conjugate values by convexity, using \eqref{varR} globally as a variational definition when needed.

\begin{lemma}\label{lem:hess}
The small solutions exist uniquely near zero. For $f$ in the reduced span the quadratic form of $R''(0)$ is
\begin{equation}\label{hess}
 \sum_{i=1}^d w_i^{-1}\sigma^2(E_i f-E_{i-1}f),
 \qquad \sigma^2(g)=\lim_n n^{-1}\int (S_ng)^2\,du
\end{equation}
for centered real $g$. The corresponding ordinary form is $\sigma^2(f)$, also on each prefix.
\end{lemma}
\begin{proof}
For centered H\"older $g$ let $v=\sum_{j\ge1}L^jg$ with Haar transfer $L$. The series converges in H\"older norm by contraction. Then $g+v-v\circ T$ lies in the kernel of $L$ and has mutually orthogonal translates by the transfer identity. Bounded telescoping shows that the variance exists and equals its squared $L^2$ norm. Vanishing is equivalent to a continuous coboundary by full support. Distinct increments $E_i f-E_{i-1}f$ are orthogonal at all iterate pairs by integrating the faster coordinate. Differentiating \eqref{linear} at zero gives the ordinary form, with bounded remainder derivatives by Cauchy's formula.

The first derivative of \eqref{left} at zero is fiber averaging, since the derivative of $a_n$ is the sum of the fiber averages. Integrate the second derivative of \eqref{fiber} over $u$ and divide by $n$. On the left is the integrated variance of the fiber sum divided by $n$, exactly $n^{-1}\int(S_n(g-E_{i-1}g))^2$ for a direction $g$ on the first $i$ coordinates. The error derivatives are uniformly bounded by analyticity. Thus $\int\Psi_i''(0)[g,g]=\sigma^2(g-E_{i-1}g)$. In \eqref{R}, $H_i'=E_i f/w_i$. The second derivative generated at step $i$ propagates by averaging and the telescoping multiplier $w_1\prod_{j<i}(w_{j+1}/w_j)=w_i$. This proves \eqref{hess}. Positivity on the quotient and the inverse function theorem conclude the proof.
\end{proof}

\subsection{One optimum for Hausdorff dimension}
Use the tuple \eqref{R} with $\nabla R(t)=z$. Equations \eqref{dimlaw} and \eqref{varR} give the lower bound and the entropy optimum in \eqref{hd}, with value $r-I_R(z)/\ell$. On $E_z$ the same probability satisfies
\begin{equation}\label{residual}
 \frac1n\log\nu(Q_n(x))=-r\ell+I_R(z)
 +\sum_{i<d} w_i\left[A_i(m_i(n))-A_i(m_{i+1}(n))\right]+o(1),
\end{equation}
where $A_i(m)=S_mH_i(\phi(x))/m$. This is \eqref{tree} after substituting \eqref{R} and pairing adjacent terms. Each difference in brackets has zero limiting harmonic average. Indeed $A_i(m+1)-A_i(m)=O(1/m)$, so replacing $\sum_{n\le N} A_i(\lfloor wn\rfloor)/n$ by the integral of $A_i(\lfloor wx\rfloor)\,dx/x$ from $1$ to $N$ costs $O(1)$ for fixed $w\ge1$. Changing $w$ then changes only bounded end integrals. Divide by $\sum_{n\le N}1/n$. Thus the \emph{sum} of residual terms is at least $-\varepsilon$ infinitely often. The corresponding heavy cells give the matching Hausdorff upper bound.

\subsection{Separate optima for packing dimension}
For every $i$ we claim
\begin{equation}\label{attain}
 \max_{\eta\in K_z} h_i(\eta)=B_i-I_{P_i}(z_{\le i}).
\end{equation}
The upper bound follows by testing the ordinary tilt at $\nabla P_i(s)=z_{\le i}$. Represent its equilibrium by ordinary downward recursion on that prefix, so $\sum_{j\le i}U_j=s\cdot G_{\le i}-P_i(s)$. Append one coordinate at a time with $H_j=t_j\cdot G_j$, $j>i$. Each added conditional leaves the preceding equilibrium unchanged by Lemma~\ref{lem:entropy}. For an earlier law $\rho$ the new-group means are
\[
 \int \partial_{t_j}\Psi_j(t_j\cdot G_j)\,d\rho.
\]
Indeed differentiating the identically zero normalized pressure of the enlarged tuple gives this equality. The map is analytic in all tilt parameters by the derivative of ordinary pressure with an added test. At all parameters zero its derivative in $t_j$ is the variance form on $g-E_{j-1}g$, $g$ a combination of $G_j$, by Lemma~\ref{lem:hess}'s fiber calculation. This is positive definite, since vanishing would place the combination in the preceding subspace. Successive implicit solutions give all requested means near zero, proving \eqref{attain}. Take the common neighborhood for the finitely many $i$. Call the resulting full tuples $\mathcal H^{(i)}$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=0.47cm,y=0.60cm,font=\small]
\fill[navy!7] (0,.25) rectangle (8,3.6);
\fill[sea!8] (8,.25) rectangle (12,3.6);
\fill[ochre!9] (12,.25) rectangle (19,3.6);
\foreach \y/\k/\a in {3/1/19,2/2/12,1/3/8}{
\node[left] at (-.25,\y) {$U_{\k}$};
\draw[navy,line width=5pt] (0,\y)--(8,\y);
\ifnum\a>8 \draw[sea,line width=5pt] (8,\y)--(12,\y);\fi
\ifnum\a>12 \draw[ochre,line width=5pt] (12,\y)--(19,\y);\fi
}
\foreach \a/\b in {0/0,8/n,12/{m_2(n)},19/{m_1(n)}}{
\draw[gray,dashed] (\a,0)--(\a,3.65);
\node[below] at (\a,0) {$\b$};}
\node[navy] at (4,4.2) {$\mathcal H^{(3)}$};
\node[sea] at (10,4.2) {$\mathcal H^{(2)}$};
\node[ochre] at (15.5,4.2) {$\mathcal H^{(1)}$};
\draw[-{Latex}] (0,0)--(21,0) node[right]{time};
\end{tikzpicture}
\caption{Orbit times entering one parameter cell at depth $n$ (three coordinates, schematic). Each horizontal bar ends when the expansion factor reaches order $b_3^n$. In a vertical band only a prefix of the conditionals contributes. Its sum is an ordinary prefix tilt for the tuple above that band. All three full laws have the same required means.}\label{fig:bands}
\end{figure}

At depth $n$ assign $\mathcal H^{(i)}$ on $[m_{i+1}(n),m_i(n))$. Precisely its first $i$ terms enter \eqref{tree} there (Figure~\ref{fig:bands}). Their sum is the ordinary tilted prefix observable minus its pressure. At any point of $E_z$ the unnormalized sums in this band equal the band length times the specified means plus $o(n)$ by subtraction of two prefixes. Therefore
\[
 J_n\longrightarrow r-\ell^{-1}\sum_i c_i I_{P_i}(z_{\le i})
\]
for these depth-dependent probabilities. The eventual heavy-cell count gives the packing upper bound.

For the reverse bound use one schedule with default tuple $\mathcal H^{(d)}$. At integers $n_k$ with $n_{k+1}/n_k\to\infty$ and $n_{k+1}>2m_1(n_k)$ impose the other bands on $[n_k,m_1(n_k))$. There are boundedly many pieces per dyadic time interval. All assigned laws have means $z$, so \eqref{typ} and geometric summation give membership in $E_z$ almost surely at \emph{all} times. At depths $n_k$ the older exceptional bands occupy $o(n_k)$ times, and the above information limit holds along that subsequence. The light-cell lower bound proves \eqref{pd}. Immersions are locally bi-Lipschitz onto their images by a nonsingular coordinate minor, so countably many charts suffice. This completes Theorem~\ref{th:dim}.

With two bases and a fixed slow law $\rho$ from a small tuple, prescribe also the means of $G$. Its pure slow groups are fixed. The same extension argument realizes nearby remaining means since the derivative stays invertible for small earlier potentials. Both dimensions then equal $\mathcal D$ of the extension. Indeed the only joint term in \eqref{tree} is the tilt on the new group up to time $n$. All other averages are determined by $\rho$. The constant probability gives the same limit on every such input, and its generic set supplies the lower bound.

\paragraph{Three active horizons.}
Take $(b_1,b_2,b_3)=(2,3,5)$ and $\phi(x)=(x,x,x)$. In the refinement from $M$ to $M+k$ the bounds for freezing earlier coordinates, before taking H\"older powers, are $(3/5)^M3^k$ and $(2^{w_2}/5)^M2^{w_2k}$. Both vanish for $k=o(M)$ since $2^{w_2}<3^{w_2}=5$. Now take
\[
 G(u,v,w)=\big(\cos(2\pi u),\ \cos(2\pi(u+v)),\ \cos(2\pi(u+v+w))\big).
\]
We have $(E_i-E_{i-1})G_i=G_i$. All iterated frequencies are distinct up to sign, so $P_i''(0)$ is half the identity and $R''(0)$ has diagonal entries $1/(2w_i)$ and zero off-diagonal entries. Each prefix cost is positive for small $z$ with $z_1\ne0$. Inverting these Hessians and using $\sum_{i\ge j}c_i=w_j$ gives
\[
 1-\HH E_z=\frac{1}{\log 5}\sum_{j=1}^3 w_j z_j^2+O(|z|^3),
 \qquad \PK E_z-\HH E_z=O(|z|^3).
\]
The quadratic terms alone do not decide simultaneous optimality.

\section{The first separation for a mixed character}\label{sec:char}

\begin{proof}[Proof of Corollary~\ref{th:gap}]
Set $P(t)=P_T(t\cdot G)$. The fiber mean vanishes. The distinct frequencies $(ap^j,bq^j)$ give Haar variance $|t|^2/2$ by orthogonality. Thus there is no pure slow constraint, and by Section~\ref{sec:opt}
\[
 \PK E_z-\HH E_z=(I_R(z)-I_P(z))/\log q .
\]
Write $\psi_t=\Psi_2(t\cdot G)$ and $P_p=P_{T_1}$. By \eqref{fiber} and \eqref{R},
\[
 P(t)=P_p(\psi_t),\qquad R(t)=P_p(\alpha\psi_t)/\alpha.
\]
In particular, constants in $\psi_t$ disappear from the difference $P-R$.

Put $c=(t_1-it_2)/2$. In the exponential defining $a_n$ each positive character contributes $c$ and each negative one $\bar c$. With signed counts $k_j$ at time $j$, the fiber integral requires $\sum_j k_j q^j=0$ after cancellation of the nonzero integer $b$. If some $k_j$ is nonzero, the first such count is divisible by $q$ and at least one later count is nonzero. At total degree $q+1$ the only possibilities are adjacent $\pm(q,-1)$, with no canceling pairs. Counts all zero give constants. The positive pattern at time $j$ contributes
\[
 C e\big(a(q-p)p^j u\big),\qquad C=c^q\bar c/q!,
\]
and the other gives its conjugate. Taking the logarithm preserves this first nonconstant homogeneous part, since the constant at tilt zero is one. The left-end subtraction \eqref{left} cancels every translate except $j=0$ once $n\ge2$. By convergence in H\"older norm,
\[
 D_t=\psi_t-\int\psi_t=
 C e(a(q-p)u)+\bar C e(-a(q-p)u)+O_{C^{\gamma_1}}(|t|^{q+2}).
\]
Since $a(q-p)\ne0$, distinct $p$-iterates of the leading pair are orthogonal, giving variance $2|C|^2$. Analytic pressure with the variance Hessian now gives
\[
 P(t)-R(t)=P_p(D_t)-P_p(\alpha D_t)/\alpha
 =(1-\alpha)\frac{(|t|/2)^{2(q+1)}}{(q!)^2}+O(|t|^{2q+3}).
\]
Both inverse tilts $t_P,t_R$ equal $2z+O(|z|^2)$ by Lemma~\ref{lem:hess}. Testing each Legendre maximum at the other optimizer gives
\[
 (P-R)(t_P)\le I_R(z)-I_P(z)\le(P-R)(t_R).
\]
The expansions agree to the required order, proving \eqref{gap}. The pressure assertion is Theorem~\ref{th:press} on the diagonal.
\end{proof}

\subsection{Local deviations and limits of the comparison}
For the reduced tests of Section~\ref{sec:opt} let $P(t)=P_T(t\cdot G)$ and $Y_n=S_nG(\phi(x))/n$. For $z$ near zero, normalized volume satisfies
\begin{equation}\label{ld}
 \lim_{\rho\downarrow0}\liminf_n n^{-1}\log\PP(|Y_n-z|<\rho)
 =\lim_{\rho\downarrow0}\limsup_n n^{-1}\log\PP(|Y_n-z|<\rho)
 =-I_P(z).
\end{equation}
Exponential Markov with $\nabla P(t)=z$ gives the upper bound. Under density proportional to $\exp(nt\cdot Y_n)$ the probability of $Y_{n,i}-z_i>\delta$ has upper exponent at most $P(t+he_i)-P(t)-h(z_i+\delta)<0$ for small $h>0$. Use the other sign too and undo the tilt on the ball, losing at most $|t|\rho$ in the exponent. This proves \eqref{ld}.

For $G(u,v)=(\cos(2\pi u),\cos(2\pi v))$ and $(u,v)=(x,x)$, product pressure adds the single-base pressures. Hence for all sufficiently small positive $y_1,y_2$ the event $Y_{n,1}>y_1,\ Y_{n,2}>y_2$ has limiting log probability per iterate $-I_{P_p^{\cos}}(y_1)-I_{P_q^{\cos}}(y_2)$, where $P_b^{\cos}(s)=P_{\times b}(s\cos(2\pi\,\cdot\,))$. Both optimizing tilts are positive by the variance test. Use them for the upper bound and \eqref{ld} just inside the quadrant for the lower bound, followed by continuity. This addresses small simultaneous thresholds in \cite[\S2.4.2]{AGKPR}.

Two cautions concern the mixed cosine. First, product dynamics retains temporal correlations. Write
$\exp(s\cos(2\pi u))=\sum_k I_k(s)e(ku)$, with positive coefficients for $s>0$ by expansion of the two exponentials. In disjoint triples of times one can use zero frequencies or either sign of $(pq,-p-q,1)$, since $(X-p)(X-q)$ vanishes at both bases. Each triple thus gives at least a factor $1+2I_{pq}I_{p+q}I_1/I_0^3>1$ over the independent-phase product.

Second, on $[0,q^{-n}]$ the sum of the mixed cosines is $n-O(1)$ by geometric summation, giving a diagonal lower exponent $s-\log q$ at each fixed $s>0$ (compare \cite[\S3.3.4]{AGKPR}). Yet as $s\to\infty$ the product pressure is $s-\log(pq)+o(1)$. Indeed a point mass at zero gives the lower bound, and accumulation laws of maximizing measures must maximize the cosine integral. Such invariant laws obey both $au+bv=0$ and $apu+bqv=0$ modulo one, hence have finite support and zero entropy. Upper semicontinuity proves the estimate. Thus the pressure comparison fails at large positive tilt.

\section{Power classes and simultaneous marginal laws}\label{sec:network}

Allow the bases and classes of Section~\ref{sec:count}, including repetitions. The affine and curved conclusions here have different scopes.
\begin{theorem}\label{th:network}
For an affine map $x\mapsto Ax+y$ on a fixed cube with \eqref{dio}, the local pressure identity \eqref{mainpress} holds for coupled potentials, uniformly in translations and bounded matrices with common \eqref{dio}. For integer $A$ on the parameter torus this comparison, locally on every finite trigonometric support and uniformly in translation, holds if and only if rows within each class are rationally independent.

For a $C^1$ map whose gradient matrix satisfies \eqref{dio} throughout the cube with common constants, let $\rho_i$ be the equilibrium of any sufficiently small real $C^k$ potential $F_i$ for $T_i$. The set on which each coordinate is generic for its respective $\rho_i$ has both dimensions
\begin{equation}\label{marg}
 r-\sum_{i=1}^d\left(1-\frac{h(\rho_i,T_i)}{\log b_i}\right)
\end{equation}
in every nonempty open part. Here $k$ may be taken as in \eqref{kchoice}.
\end{theorem}
For instance one input can give the rows $1,\sqrt2$ at bases $2,4$, and another row $1$ at base $3$. Indeed $|m+\sqrt2n|\ge (|m|+\sqrt2|n|)^{-1}$ off zero by taking the conjugate. On the other hand the integer rows of $x,y,x+y$ at bases $2,4,8$ have a relation invisible to pairwise tests. When $A$ has full row rank over the integers in the sense of rank $d$ over $\mathbb Q$, the parameter torus pushes Haar to Haar exactly. The comparison is useful also for ranks below $d$.

One special case of the marginal formula on regular curves has a direct earlier route. In two independent bases, if one requested law is Haar, a smooth Gibbs law for the other coordinate is quasi-product by \cite[Theorem 1.2]{BF}. Its full radix inverse branches are a regular affine system with disjoint interiors. By Hochman and Shmerkin \cite[Theorem 1.4]{HS}, a change to the other coordinate gives normality almost surely. Indeed on a small closed chart the change extends to a $C^1$ diffeomorphism of the line by continuing its nonzero derivative constantly beyond the endpoints. The Gibbs law has full support and cylinder information converging after normalization to entropy divided by log base on its typical points by the cylinder Gibbs formula, so this already gives the lower bound locally. The upper bound follows by the same cylinder formula and counting on the non-Haar coordinate alone.

\begin{proof}
The affine assertion follows immediately from the first form of Lemma~\ref{lem:affine}, after rescaling the cube, and \eqref{linear}. For integer rows the independence condition implies \eqref{dio} with $\tau=0$.

For the curved marginal assertion use a dyadic tree as in Proposition~\ref{prop:tree}, with horizons $m_i(M)=\lfloor M\log2/\log b_i\rfloor$ and functions $U_i=F_i-P_{T_i}(F_i)$ of a single coordinate. There are no slower arguments to freeze. Choose the same step conditions with $2$ in place of $b_d$. The linearization and oscillation bounds still hold by geometric summation. The rows at block start are $2^{-M}b_i^{m_i(M)}\nabla\phi_i$. To verify \eqref{dio}, put $J=\lfloor M\log2/\log r_C\rfloor$. In class $C$ the multipliers are
\[
 2^{-M}r_C^J r_C^{-(J\bmod p_i)}.
\]
After removing a common bounded factor bounded away from zero, and clearing one bounded power of $r_C$, the integer coefficients remain integers of comparable norm and are still nonzero as a vector. Thus the second form of Lemma~\ref{lem:affine} applies uniformly. The same parent normalization, partial-step estimate and boundary argument give
\[
 \log\nu(Q_n)=-rn\log2+
 \sum_i \big(S_{m_i(n)}F_i(\phi_i(x))-m_i(n)P_{T_i}(F_i)\big)+o(n).
\]
Compare with $F_i+\varepsilon D$ for one coordinate, over all times. The disjoint-cell ratio bound of Proposition~\ref{prop:tree}, both signs and pressure differentiation give typicality for every trigonometric test along $m_i(n)$, which hits every nonnegative integer. Thus the simultaneous set has full mass. On it the normalized information tends to \eqref{marg} by the ordinary equilibrium identity. The grid estimates prove the dimensions without any joint convergence assumption.

Finally suppose $\sum_{i\in I}h_iA_i=0$ in one class with nonzero integers $h_i$, and use translation zero and $F=s\sum_{i\in I}\cos(2\pi h_i u_i)$ for any $s>0$. We give the elementary positive Fourier coefficient argument, which also handles a zero row. The product integral is the sum of weights $w(a)=\prod_{i,j}I_{a_{ij}}(s)$ over arrays with $\sum_{j<n}a_{ij}b_i^j=0$ for every participating row. Put $L'=\operatorname{lcm}_{i\in I}p_i$. There are $m\gg n$ synchronized slots $j_i(t)=tL'/p_i<n$ at which all powers equal $r_C^{tL'}$. For each subset $S$ of slots increase all participating entries there by one, an increment $v_S$. All resulting arrays survive restricted integration. The row frequency divided by $h_i$ equals $\sum_{t\in S}r_C^{tL'}$, recovering $S$ by ordinary digits and hence the original array by subtraction.

For fixed $s>0$,
\[
 a_s=\inf_{j\in\Z}\frac{\sqrt{I_{j+1}(s)I_{j-1}(s)}}{I_j(s)}>0
\]
by symmetry $I_{-j}=I_j$ and the asymptotic relation
\[
 I_j(s)=\sum_{k\ge0}\frac{(s/2)^{2k+j}}{k!(k+j)!}
 =\frac{(s/2)^j}{j!}\left(1+O_s(1/j)\right)\qquad(j\to\infty).
\] Pair opposite original arrays. The arithmetic--geometric mean gives
$\tfrac12(w(a+v_S)+w(-a+v_S))\ge w(a)a_s^{|I||S|}$.
Summing the absolutely convergent series gives a restricted-to-product ratio at least $(1+a_s^{|I|})^m$. This is strict exponential excess at zero translation for every $s>0$, proving necessity for the uniform assertion.
\end{proof}

\section{A diagonal construction with joint slow Haar law}\label{sec:slow}

We finish with a different regime of the same common-input problem. Write $2\le p_1<\cdots<p_s<q$ for integer bases with $\log_q p_i$ irrational for each $i$. The slow bases may share powers with one another. Write $T=(\times p_1,\ldots,\times p_s,\times q)$, $P_*=\prod_i p_i$, and let $V(x)$ be the weak accumulation set of the empirical measures starting at $(x,\ldots,x)$. Denote the slow projection of an invariant law $\mu$ by $\mu_-$, with entropy $h(\mu_-)$ for the slow product map. Put $r(\mu)=h(\mu)-h(\mu_-)$.

\begin{theorem}\label{th:slow}
Let $K$ be a nonempty compact connected family of invariant laws with joint slow projection equal to Haar on $\T^s$. In every interval with interior the set $X_K=\{x:V(x)=K\}$ is nonempty and
\begin{equation}\label{slowdim}
 \HH X_K=\inf_{\mu\in K}\frac{r(\mu)}{\log q},\qquad
 \PK X_K=\sup_{\mu\in K}\frac{r(\mu)}{\log q},\qquad
 r(\mu)=h(\mu)-\log P_* .
\end{equation}
The upper bounds with the actual slow entropy require neither irrationality nor the Haar assumption.
\end{theorem}

There is no ergodicity or regularity condition on the fast process or the joining. The all-Haar case follows already from the almost everywhere joint normality theorem of Bergelson and Son \cite[Theorem 1.2(1)]{BS}. Algom \cite[Theorem 1.1(1)]{AH} gives joint genericity with fast Haar for a positive-entropy ergodic slow source in the two-base case. We give two product reductions below.

There is a related lifting question on full shifts. Given a generic name for one marginal of a joining, one can choose a second name making the pair generic for the joining \cite[Theorem 2.10]{CDS}. See also Kamae's finite-alphabet theorem as stated in \cite[Theorem 1.2]{DW} and the weak specification version for quasi-generic pairs with an ergodic lifted marginal \cite[Theorem 1.3]{DW}. On the diagonal, the fast name itself determines the slow input.

\paragraph{Copying versus independence.}
For bases $2,3$ let $(u_j)_{j\ge0}$ be independent fair bits. Compare the joining with simultaneous digit pairs $(u_j,u_j)$ to the product of its marginals. In both laws the ternary digit has distribution $(1/2,1/2,0)$. Their conditional entropy rates are $0$ and $\log 2$, respectively. By \eqref{slowdim} each generic set meets every interval with interior. For the copying law both dimensions are zero, while for the product both are $\log 2/\log 3$. In the copying case the two digits agree with frequency one since digit boundaries are null for both marginals. Exact agreement would give $\sum_{j\ge0}(2^{-j-1}-3^{-j-1})u_j=0$, forcing every bit to vanish.

\subsection{Upper bounds by conditional coding}\label{sec:code}
As in Section~\ref{sec:conditional}, use ordinary digits indexed from zero, taking terminating expansions at ambiguities. All invariant symbolic lifts preserve both entropies. For a lift $\lambda$ let $U,V$ be simultaneous slow and fast words of length $m$. Then
\[
 r(\mu)=\lim_m m^{-1}H_\lambda(V\mid U)=\inf_m m^{-1}H_\lambda(V\mid U).
\]
The limit follows by subtracting block entropy rates, and the infimum by subadditivity of conditional entropy under concatenation and stationarity. In particular $r$ is upper semicontinuous by compactness of lifts and continuity of each finite block expression.

Fix a compact set $C$ of invariant laws and $R=\sup_C r$. For each invariant lift projecting into $C$ choose $m$ large and a strictly positive probability kernel $k(v\mid u)$ with
\begin{equation}\label{coding}
 \frac1m\int-\log k(V\mid U)\,d\lambda+\frac{s\log 2}{m}<R+\varepsilon .
\end{equation}
Use its conditional law smoothed toward uniform. These inequalities define open tests on symbolic probabilities. Finitely many cover the compact set of lifts. Any sequence of empirical circle laws at lengths $N\to\infty$ approaching $C$ must eventually pass one of the tests on the corresponding symbolic empirical law. Otherwise a subsequential symbolic limit would be an invariant lift missing the cover.

A $q$-prefix of length $n$ restricts $x$ to an interval of length $q^{-n}$. For fixed $m$ and $n$ large, $p_i^{n+m}q^{-n}<1$, so the possible slow words at time $n$ number at most two per coordinate, including carries. Mix $k(\cdot\mid u)$ equally over the at most $2^s$ possible slow tuples to encode the next fast block. The realized cost is at most $-\log k(V\mid U)+s\log2$. For each residue modulo $m$, concatenate the kernels on disjoint blocks through time $N$, using uniform digits before the fixed starting threshold and at the incomplete end. These are $m$ probability laws on words of length $N$. Their average realized cost is at most $N$ times the left side of \eqref{coding} for the symbolic empirical law, plus $O_m(1)$, since discarded costs are nonnegative. Hence at one residue each passing word costs at most $N(R+\varepsilon)+O_m(1)$. By normalization and the finite cover at most $O(\exp(N(R+\varepsilon)))$ prefixes pass.

For $C=\{\mu\}$ this gives a limsup cover for every input with $\mu\in V(x)$ and hence the Hausdorff upper bound for each $\mu\in K$. For $C=K$ the tests hold eventually if $V(x)\subset K$, giving the packing upper bound by the grid estimates. These arguments apply to any compact $C$ with $V(x)\cap C\ne\varnothing$ or $V(x)\subset C$, respectively.

\subsection{Product targets on the diagonal}
\paragraph{A positive-entropy fast source.}
With one or two slow coordinates and a positive-entropy ergodic fast law $\eta$, typical inputs for $\eta$ already have joint slow Haar by Hochman and Shmerkin \cite[Theorem 1.10]{HS} or Algom \cite[Theorem 1.1(2)]{AH}, using $q$ as the source base. Every joint limit also has fast marginal $\eta$. On this compact class $r(\mu)\le h(\eta)$, and equality forces independence. Indeed
$r(\mu)=h(\eta)+\lim_m H(U\mid V)/m-\log P_*$, and the limit is an infimum with each term at most $\log P_*$. Equality gives independence in every equal-length block and hence the product. On the compact subset at weak distance at least $1/k$ from the product, upper semicontinuity therefore gives a strict deficit whenever the subset is nonempty. The preceding limsup cover excludes these limits for $\eta$-almost all inputs by Shannon--McMillan--Breiman for fast digits and the grid mass bound. Take the countable union in $k$. To localize, insert a fixed fast prefix by $x\mapsto(x+j)/q^a$. This similarity preserves the fast limit and the dimension bound excluding exceptional sets. Joint slow Haar follows from the smooth-coordinate clause of \cite[Theorem 1.10]{HS} or the common affine change in \cite[Theorem 6.1(2)]{AH}. This deduces the product result in these cases from earlier inputs and the upper count.

\paragraph{One slow base and a connected family.}
Let $p=p_1$ be the only slow base, let $\mathcal A$ be any nonempty compact connected family of $\times q$-invariant laws and set
\[
 K=\{du\times\eta:\eta\in\mathcal A\},\qquad
 Y=\{y:V_q(y)=\mathcal A\},
\]
where $V_q$ uses only the fast orbit. We show that $X_K$ has both dimensions of $Y$, locally in every interval. This follows from a weighted use of the proof of Becher, Bugeaud and Lew Deveali \cite[Lemmas 9--10]{BBL}, even for nonergodic fast laws of zero entropy.

Use the set $S$ of Lemma 10 of \cite{BBL} for base $q$, numbering positions from one. This set has density zero and satisfies their two sparsity conditions. Fix $y$, replace its digits on $S$ by zeros to obtain $y_0$, and let $X$ have independent uniform digits on $S$ and zeros elsewhere. Then $x=y_0+X$ is formed without carries. For integers $h\ne0$ and $l$, set $a_n=e(hp^ny_0+lq^ny)$ and let $\sigma$ be the law of $X$. We have
\[
 \E\left|\frac1N\sum_{n=1}^N a_n e(hp^n X)\right|^2
 \le \frac1{N^2}\sum_{j,k=1}^N
       |\widehat\sigma(h(p^j-p^k))|
 \ll (\log N)^{-1.001}.
\]
Indeed the proof of \cite[Lemma 9, (7)]{BBL} takes absolute values of the Fourier factors before estimating the double sum, so the deterministic weights disappear. The bound uses multiplicative independence of $p,q$. The squared moduli are almost surely summable with weight $1/N$. Thus the averages tend to zero, since an excursion above any fixed positive threshold in modulus persists above half that threshold for a proportional number of steps.

For each fixed $m$, the next $m$ digits of $x,y$ agree outside a set of starting times of density zero. Hence replacing $q^ny$ by $q^nx$ in the phase costs at most $2\pi |l|q^{-m}+o(1)$ on average. Let $m$ grow and intersect the probability-one events over $h,l$. Every joint limit is then Haar times its fast projection by uniqueness of Fourier coefficients, and $V_q(x)=V_q(y)$ by the same window estimate. For each $y\in Y$ we can therefore choose an $x\in X_K$ sharing its digits off $S$ and its first $a$ digits for any fixed $a$, since matching the finitely many random digits there has positive probability.

Erasing the digits on $S$ preserves both dimensions of any set in the digit metric. The map is Lipschitz, and each erased prefix of length $n$ lifts to at most $q^{|S\cap[1,n]|}=q^{o(n)}$ prefixes. Lifting cylinder covers thus preserves the Hausdorff bound with arbitrarily small exponent loss, and lifting counts gives the same for upper box dimension and hence packing dimension by countable covers. Digit and circle dimensions agree since intervals of length $q^{-n}$ meet boundedly many grid cells of that depth. Within each prefix cylinder the erased images of $X_K$ and $Y$ coincide, using also $X_K\subset Y$. This proves the dimension comparison.

Here is the one-base argument for a connected family, allowing nonconvex sets beyond the hypothesis of \cite[Theorem 6]{Reeve}. We have
\[
 \HH Y=\inf_{\eta\in\mathcal A}\frac{h(\eta)}{\log q},\qquad
 \PK Y=\sup_{\eta\in\mathcal A}\frac{h(\eta)}{\log q}.
\]
The upper count of Section~\ref{sec:code} applies with no slow letters. For the lower bounds take $\eta_j\in\mathcal A$ with limit set $\mathcal A$ and successive distances tending to zero, including entropy near-maximizers in the chains of Corollary~\ref{cor:cluster}. Fix any initial digit cylinder. On stages $[N_j,N_{j+1})$ with $N_{j+1}/N_j\to\infty$ draw independent words of length $m_j=j+1$ from the canonical digit law of $\eta_j$, choosing stage lengths divisible by $m_j$. The information per word is bounded on its support for each $j$ and has mean at least $m_j h(\eta_j)$. An $l$-letter cylinder count within one word has expectation $(m_j-l+1)$ times its target probability for $m_j\ge l$, losing at most $l-1$ starts at a join.

For a fixed tolerance $\varepsilon_j>0$ and finite list of cylinders, bounded independent increments give probability at most $C_j e^{-c_j M}$ of a deviation from expectation exceeding $\varepsilon_j M$ in any listed count or the information sum over complete words of $[N_j,M)$. Take $\varepsilon_j\downarrow0$ and lists exhausting the cylinders. Choose $N_j$ so that $m_j/N_j\to0$ and the bounds sum over $M\ge N_j$ to less than $2^{-j}$. Almost surely the stage ends then approach their targets and intermediate empirical laws approach the shrinking segments between successive targets, by continuous digit evaluation on the circle. The information gained by time $M$ in stage $j$ is at least $(M-N_j)h(\eta_j)-o_j(1)M$, since a partial word has nonnegative information. The errors sum to $o(M)$ because $\sum_{i\le j}N_i=O(N_j)$. The lower information rate is at least the entropy infimum. At the ends of stages with entropy approaching the supremum, the information rate is at least that supremum up to $o(1)$. The grid estimates of Section~\ref{sec:opt} finish the argument.

The weighted estimate forces independence. To realize dependent joinings we will instead sample fast blocks conditionally on predictions of the slow words. With several slow bases these predictions must have the correct \emph{joint} frequencies.

\subsection{Predicting slow words from fast digits}
Choose $\mu_j\in K$ with accumulation set $K$, successive weak distances tending to zero and $\limsup_j r(\mu_j)=\sup_K r$. Use the finite chains in Corollary~\ref{cor:cluster}, including near-maximizers in the nets. Take canonical digit lifts. Put $m_j=j+1$ and choose deterministic stage boundaries $N_j$ divisible by $m_{j-1},m_j$ (take $m_0=1$), with $N_{j+1}/N_j\to\infty$. Below we give further lower bounds on $N_j$ independent of $N_{j+1}$. Fix the first $N_1$ fast digits to put the cylinder inside a desired interval.

Let $D_b$ be the fast digits, $x_{<t}=\sum_{b<t}D_bq^{-b-1}$, $\cF_t=\sigma(D_0,\ldots,D_{t-1})$, and choose $\log_q p_s<c<1$. At each block start $n=N_j,N_j+m,\ldots,N_{j+1}-m$ of stage $j$, $m=m_j$, predict the slow length-$m$ word at $n$ from $x_{<\lfloor cn\rfloor}$. Call it $\widehat U_n$ and write $U_n$ for the true word. From independent fresh seeds draw
\begin{itemize}
\item a uniform digit $D_n$,
\item the remaining $m-1$ digits $W_n$ with kernel $k_j(w\mid\widehat U_n)$, the law under $\mu_j$ of $V[1:m]$ given $U$ (indices $1,\ldots,m-1$).
\end{itemize}
All slow words have mass $P_*^{-m}$. The second draw uses no information from the first. The first digits of the blocks alone give zero mass to each infinite string, so ambiguous fast expansions have probability zero.

Before choosing any boundaries, fix all kernels and then tolerances $\eta_j\downarrow0$ and $0<\delta_j\le\eta_j/6$ such that
\[
 \eta_j\max_{u,w:\ k_j(w\mid u)>0}\log(q/k_j(w\mid u))\longrightarrow0 .
\]
This is possible by finiteness at each stage. We will impose the bounds for sampling and for conditional word counts together when choosing $N_j$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=0.55cm,y=0.68cm,font=\small]
\fill[navy!10] (0,0) rectangle (6,1);
\draw[navy] (0,0) rectangle (6,1);
\node[navy] at (3,.5) {known at $b$};
\foreach \a in {8,11,14,17}{
\fill[sea!10] (\a,0) rectangle (\a+3,1);
\fill[ochre!80] (\a,0) rectangle (\a+.55,1);
\draw[sea] (\a,0) rectangle (\a+3,1);
}
\draw[gray,dashed] (6,0)--(8,0) (6,1)--(8,1);
\foreach \a/\b in {6/{ct},8/{b},14/{R},20/{t}}{
\draw (\a,0)--(\a,-.18) node[below] {$\b$};}
\draw[{Latex}-{Latex},navy] (8,1.45)--node[above] {$2L$ complete blocks} (20,1.45);
\draw[navy,-{Latex}] (3,1.1) -- (3,2.1) -- (6.2,2.1) -- (7.4,1.21) -- (9.5,1.21);
\node[navy,anchor=south] at (4.6,2.1) {predictors};
\draw[ochre,-{Latex}] (11.25,-1.1)--(11.25,-.06);
\node[ochre,below] at (11.25,-1.1) {fresh first digit};
\draw[sea,-{Latex}] (18.7,-1.1)--(18.7,-.06);
\node[sea,below] at (18.7,-1.1) {sampled suffix};
\end{tikzpicture}
\caption{A conditioning window with $L=2$ (schematic). The predictors for all four sampled suffixes read only digits before $ct<b$. Conditional on the history at $b$, the two first digits left of $R$ already give the two multiplier bounds in \eqref{multipliers}. The character is truncated at $t$ to avoid conditioning on future adaptive draws.}\label{fig:window}
\end{figure}

\begin{lemma}\label{lem:sampling}
Given any $\delta_j>0$, one can choose the boundaries so that almost surely for all sufficiently large $j$, simultaneously for every block boundary $M\in[N_j,N_{j+1}]$,
\begin{equation}\label{sample}
 \sum_u\left|\#\{n:U_n=u\}-B P_*^{-m}\right|
 +\#\{n:\widehat U_n\ne U_n\}\le\delta_j M/m ,
 \qquad B=(M-N_j)/m .
\end{equation}
Here $n$ runs over block starts in $[N_j,M)$.
\end{lemma}
\begin{proof}
For fixed $j$ it suffices to secure, for finitely many nonzero $a\in\Z^s$ and arbitrarily small prescribed $\tau>0$,
\begin{equation}\label{samplefourier}
 \left|\sum_n e(\Omega_n x)\right|\le\tau M/m,\qquad \Omega_n=\sum_i a_i p_i^n .
\end{equation}
Indeed sandwich indicators of the finitely many slow word boxes by continuous functions with arbitrarily close Haar integrals, then uniformly approximate by trigonometric polynomials, adjusting constants outward. Also majorize a thin neighborhood of all their boundaries with arbitrarily small integral. The prediction error on coordinate $i$ is at most $p_i^n q^{-\lfloor cn\rfloor}$, so outside this neighborhood the words agree for large $N_j$. Since $B\le M/m$, choose errors small enough in total to give \eqref{sample}.

Fix a test, let $p$ be the largest base with nonzero coefficient $A$, and put $\alpha=\log_q p$. Then $\Omega_n=Ap^n+O_a(p^n\rho^n)$ for some $\rho<1$ by distinctness. Centers $\alpha n$ are in stage $j-1$ or $j$ for large $N_j/N_{j-1}$. Let $h$ be the block length of the containing stage. Put
\[
 R=h\lfloor\alpha n/h\rfloor,\quad v=\alpha n-R,\quad
 b=R-hL,\quad t=R+hL
\]
for a large integer $L$ fixed within this test. Discard the bounded number of starts near $\alpha n=N_j$ for which $[b,t)$ crosses this boundary. By increasing $N_j$ the windows lie above $N_{j-1}$ and below $N_{j+1}$, and satisfy $ct<b$. They consist of complete blocks by divisibility. All their predictors are $\cF_b$-measurable, so conditional on $\cF_b$ the fresh first digits are independent of one another and of all suffixes in that window (Figure~\ref{fig:window}).

The truncated variable $Y_n=e(\Omega_n x_{<t})$ is $\cF_t$-measurable and differs from $e(\Omega_n x)$ by at most $C_a q^{h-hL}$. With $D_q(z)=q^{-1}\sum_{j=0}^{q-1} e(jz)$, using just the first digits at $R-hl$, $1\le l\le L$, gives
\begin{equation}\label{multipliers}
 |\E(Y_n\mid\cF_b)|\le\prod_{l=1}^L |D_q(\Omega_n q^{-R+hl-1})|
 \le f_{h,L}(v)+o(1),\quad
 f_{h,L}(v)=\prod_{l=1}^L |D_q(Aq^{v+hl-1})|.
\end{equation}
The last error tends uniformly to zero for fixed stage data by exponential dominance. Orthogonality gives
\[
 \int_0^1\left|\prod_{l=1}^L D_q(q^{hl}z)\right|^2\,dz=q^{-L},
\]
since the $q^L$ sums $\sum_{l=1}^L d_l q^{hl}$ with $0\le d_l<q$ are distinct in base $q^h$. For uniform $v$ on $[0,h)$ the variable $z=Aq^{v-1}$ has density $1/(h|z|\log q)$ on a bounded interval away from zero. Its periodization is bounded, so Cauchy--Schwarz gives
$\frac1h\int_0^h f_{h,L}(v)\,dv\ll_{A,h}q^{-L/2}$.

Fix $L$ making both this mean and the truncation error small for the two possible $h$. On successive starts $v/h$ rotates by $\alpha m/h$, irrational. Consecutive averages of this bounded Riemann integrable function converge to the mean uniformly in initial phase by continuous majorants and minorants and geometric sums for characters. Each range of $h$ is consecutive up to the bounded omissions. Short ranges cost a fixed constant, absorbed by large $N_j$. Thus the sum of conditional mean bounds, truncation errors and omissions is at most $\tau M/(2m)$.

In each range color starts by block number modulo a fixed integer $H$ with $\alpha mH>2hL+2h$. Within a color the windows are disjoint in chronological order. Hence $Y_n-\E(Y_n\mid\cF_b)$ are bounded martingale differences by the tower property at the successive window ends. Apply Azuma's inequality to real and imaginary parts with threshold a fixed fraction of $\tau M/m$ per color. Since there are at most $M/m$ terms, the failure probability for each $M$ is at most $C_j e^{-c_j M}$ for some $c_j>0$. Sum over all $M\ge N_j$ and the finitely many tests, making the total less than $2^{-j}$ by increasing $N_j$. This is an \emph{unconditional} union bound. A window in stage $j-1$ can already be known at $N_j$, so conditioning on that entire history would be invalid. The choices use only the two block lengths, the previous boundary and fixed stage tests, independently of the next boundary. Borel--Cantelli proves the lemma.
\end{proof}

\subsection{Joint realization and information}
\begin{proof}[Completion of the proof of Theorem~\ref{th:slow}]
For each pair $(u,w)$ the variables
\[
 \one_{\widehat U_n=u}\big(\one_{W_n=w}-k_j(w\mid u)\big)
\]
are martingale differences in the consecutive block filtration. For each of the $P_*^m q^{m-1}$ pairs, apply Azuma's inequality with threshold $\eta_j M/(2m P_*^m q^{m-1})$. Taking the union over pairs and $M\ge N_j$ costs probability below $2^{-j}$ for sufficiently large $N_j$, independently of $N_{j+1}$. Thus eventually almost surely the total absolute error is at most $\eta_j M/(2m)$ at every block boundary. By \eqref{sample}, the predicted word counts differ from uniform counts in $\ell^1$ by at most $3\delta_j M/m$. Multiplication by the kernel preserves this bound. Hence the counts of $(\widehat U_n,W_n)$ differ in $\ell^1$ from $B P_*^{-m} k_j(w\mid u)$ by at most $\eta_j M/m$. Replacing predicted words by actual ones in empirical counts costs at most twice the mismatch count. For information we retain the predicted words, since a mismatch may create a pair outside the kernel support.

For a fixed simultaneous cylinder of length $l$, its indicator at each offset $1,\ldots,m-l$ is determined by $(U_n,W_n)$ and has exactly the target expectation under the displayed block law by stationarity of the lift. At most $O(l)$ offsets per block are lost. The count errors summed over offsets are $O(\eta_j M)$, with an additional $O(m)$ at an incomplete block. It follows by uniform cylinder approximation on the shift that for each continuous test the unnormalized stage sum differs from $(M-N_j)$ times its $\mu_j$ integral by $o_j(1)M$ uniformly through every prefix, using $m_j/N_j\to0$. At the stage end the empirical law approaches $\mu_j$ because $N_j/N_{j+1}\to0$. Inside the stage it approaches the convex combination of $\mu_{j-1},\mu_j$ with weights $N_j/M,1-N_j/M$. Their distances tend to zero, proving $V(x)=K$ almost surely even for nonconvex $K$.

Let $\nu$ be the constructed law. Each completed block contributes exactly $\log(q/k_j(W_n\mid\widehat U_n))$ to the negative log fast-prefix probability. Under the target block law the mean cost is
\[
 \log q+H_{\mu_j}(V[1:m]\mid U)\ \ge\ H_{\mu_j}(V\mid U)\ \ge\ m r(\mu_j)
\]
by the chain rule and Section~\ref{sec:code}, using the indicated symbolic lift. The predicted counts therefore give a stage information increment of at least $(M-N_j)r(\mu_j)-o_j(1)M$. An incomplete block contributes nonnegative information and costs at most $m\log q$ in this lower estimate. Accumulated errors are $o(M)$ since earlier endpoints sum to $O(M)$ and the stage error coefficients tend to zero. Thus the lower limit of information divided by $M$ is at least $\inf_K r$, and its upper limit at least $\sup_K r$ by stage ends. The grid lower bounds in Section~\ref{sec:opt} with base $q$ give \eqref{slowdim}. Nonemptiness follows from the construction even at zero rate.
\end{proof}

\begin{corollary}
For a continuous vector observable $\Phi$ impose a mean $z$ together with joint slow Haar genericity on the diagonal. Both dimensions equal $\max r(\mu)/\log q$ over invariant laws with that slow projection and mean $z$. One may require a Haar fast marginal as well by adding it to the constraints. The set is empty exactly when the constraints are infeasible.
\end{corollary}
\begin{proof}
All accumulation laws lie in the compact constraint set. Use the upper count of Section~\ref{sec:code} and Theorem~\ref{th:slow} for a maximizing singleton, which exists by upper semicontinuity when feasible.
\end{proof}

\begin{example}
For bases $2,3$ let a fair binary digit select the ternary conditional distribution $(2/3,1/3,0)$ or $(0,1/3,2/3)$, and take independent copies of the pair over time. Both marginals are Haar. For this dependent law both generic dimensions are $H(2/3,1/3,0)/\log3<1$, by its conditional entropy. For the full segment of mixtures of this invariant law and product Haar, entropy is affine. Requiring exactly that accumulation segment gives the same Hausdorff dimension and packing dimension one. Every such number is normal in both bases.
\end{example}

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}